\documentclass[12pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[textwidth=139mm,textheight=208mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{RGB}{23,50,76}
\definecolor{sea}{RGB}{0,98,92}
\definecolor{brick}{RGB}{152,62,29}
\usepackage[unicode]{hyperref}
\hypersetup{pdftitle={Character degrees and congruence class counts in graphical groups},pdfsubject={Group enumeration, point counts and class-counting zeta functions},pdfauthor={},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\calG}{\mathcal G}
\newcommand{\p}{\mathfrak p}
\newcommand{\m}{\mathfrak m}
\newcommand{\G}{\Gamma}
\newcommand{\ep}{\varepsilon}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\op}{\operatorname}
\newcommand{\trp}{\mathsf T}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\Irr}{Irr}

\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\val}{val}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\tikzset{dot/.style={circle,fill=ink,inner sep=1.9pt},unit/.style={circle,draw=sea,fill=sea!10,inner sep=2.6pt,line width=.8pt},edge/.style={line width=.85pt,ink},support/.style={line width=1.2pt,sea},aux/.style={line width=.7pt,dashed,brick}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{sea}\small GROUP THEORY \quad / \quad ALGEBRAIC COMBINATORICS}\par
\vspace{1em}
{\color{ink}\LARGE\bfseries Character degrees and congruence class counts in graphical groups\par}
\end{center}
\begin{abstract}
For a graphical group over a finite chain ring of length $k$ with residue field of order $q$, we compare the number of irreducible characters of degree $q^i$ with the distribution of conjugacy class sizes. In all graphs the character counts are polynomial in $q$ for $i<2$, and in bipartite graphs for $i<3$. At every fixed index from the respective threshold onwards, signed combinations encode arbitrary affine point counts up to explicit nonvanishing factors. One choice of graphs and signs works at every level and in every residue characteristic. At the threshold, one can find a single graph of arbitrarily high connectivity with non-PORC behaviour simultaneously at every level.

In contrast, each class-size multiplicity is a polynomial in $q-1$ with nonnegative integer coefficients. A maximum over rooted forests gives the full distribution, and chains of faces give its rational generating function. A spanning-tree optimization determines the leading local pole and a finite lattice optimization determines the global abscissa over any number field. We give formulas for both pole orders and construct connected graphs with reduced denominators $2^{d+1}$ and $2^d+1$. Examples on eleven and twenty-two vertices have local pole $63/4$ and global abscissa $131/4$, respectively.
\end{abstract}

\begingroup\small


\noindent\textbf{Provenance.} AI systems developed the arguments and prepared the text under human direction. No human authorship or independent verification is claimed.
\endgroup
\clearpage
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $\G=(V,E)$ be a finite simple graph with $n$ vertices and $m$ edges. Choose an orientation for each edge. Over a finite commutative ring $R$ with identity the graphical group $\calG_\G(R)$ consists of pairs in $R^V\times R^E$, with multiplication
\begin{equation}\label{law}
 (x,z)(y,w)=\bigl(x+y,z+w+(x_u y_v)_{u\to v\in E}\bigr).
\end{equation}
When $R$ is a finite field, the number of conjugacy classes is a polynomial in the field size. So is the number of classes of any specified size, with sizes indexed by powers of the field size \cite{RV,Ross}. The total number of irreducible complex characters equals the total number of classes. How much of the polynomiality survives if we count characters of a specified degree?

We study this question over fields and their local thickenings. A finite chain ring here is a finite commutative local principal ideal ring. Write $\m=(\pi)$ for its maximal ideal, $\F_q$ for its residue field and $k$ for its length. Thus $\m^k=0$, $\m^{k-1}\ne0$ and $|R|=q^k$. We take $k\ge1$ unless we specify the trivial level. Examples with the same length and residue field include $\Z/p^k\Z$ and $\F_p[t]/(t^k)$ for $q=p$. Set
\[
 c_i(\G,R)=\#\{\chi\in\Irr(\calG_\G(R)):\chi(1)=q^i\}.
\]
Every character degree is such a power and every class size is also a power of $q$. We will see why the two refined counting problems differ.

\subsection{The transition for character degrees}

In a theorem about all graphs put $i_0=2$. In a theorem restricted to bipartite graphs put $i_0=3$. We use signed sums with repeated terms allowed. A graph of vertex connectivity at least $r$ has more than $r$ vertices and remains connected upon deleting fewer than $r$ of them.

\begin{thm}[Character counts]\label{intro:characters}
Fix either graph class above.
\begin{enumerate}
\item For every graph in the class, every $k$ and $0\le i<i_0$, one polynomial in $\Z[q]$ gives $c_i(\G,R)$ throughout that length.
\item Fix $i\ge i_0$ and $r\ge1$. Given any affine scheme $Y$ of finite type over $\Z$, there exist graphs $\G_j$ in the class of a common order $n$, each of vertex connectivity at least $r$, signs $\ep_j$ and a polynomial $P\in\Z[X]$ positive at every prime power such that
\begin{equation}\label{intro:identity}
 \sum_j\ep_j c_i(\G_j,R)
   =q^{(k-1)n}P(q)\,\#Y(\F_q)
\end{equation}
for every finite chain ring $R$. All choices on the left are independent of the ring and of its length.
\item At the threshold itself, for each fixed $k$ and $\G$ in the class,
\[
 c_{i_0}(\G,R)-q^{(k-1)n}c_{i_0}(\G,\F_q)
\]
is a polynomial in $q$ with integer coefficients, uniform in $R$ of length $k$.
\end{enumerate}
\end{thm}

The multipliers $P$ are specified in Theorems~\ref{general} and~\ref{bip}. The proof uses all the terms of a signed family. It gives a separate consequence for single graphs. A function on primes is \emph{PORC} if there is a positive modulus making the function polynomial on each residue class, allowing finitely many exceptions. We use the same convention with rational functions in place of polynomials when explicitly stated.

\begin{cor}\label{intro:nonporc}
For each fixed $k$ and $i\ge i_0$, choose one ring of length $k$ and residue field $\F_p$ at each prime. Some graph in the class, of any prescribed minimum connectivity, has $c_i$ non-PORC as a function of $p$. At $i=i_0$ one graph works simultaneously for all $k$ and all choices of rings.
\end{cor}

Section~\ref{sec:arithmetic} gives a stronger linear independence statement and treats fixed residue degree. The distinction between polynomiality and polynomiality on residue classes is significant even at a fixed rank.

\subsection{Class sizes and their generating functions}

An oriented rooted forest below is a spanning forest in which each component has a chosen root and each edge points away from that root. Isolated vertices count as trees. For a nonnegative weight vector $b$ on $V$, define
\[
 s(b)=|\{v:b_v>0\}|,\qquad |b|=\sum_v b_v,\qquad
 h(b)=\max_F\sum_{u\to v\in F} b_u.
\]
The orientation in this maximum depends on the roots and may differ from that in \eqref{law}.

\begin{thm}[Class-size enumerator]\label{intro:forest}
Over every finite chain ring of length $k$, the number of classes of size $q^j$ is $[Y^j]P_{\G,k}(q,Y)$, where
\begin{equation}\label{main:P}
 P_{\G,k}(X,Y)=
 \sum_{b\in\{0,\ldots,k\}^V}
  (X-1)^{s(b)}X^{|b|-s(b)+km-h(b)}Y^{h(b)}.
\end{equation}
In particular $P_{\G,k}\in\N[X-1,Y]$, with $0\in\N$. The whole series $\sum_{k\ge0}P_{\G,k}(X,Y)T^k$ has an explicit rational expression indexed by chains in a polyhedral subdivision of the unit cube.
\end{thm}

At level zero take $P_{\G,0}=1$. Section~\ref{sec:cones} gives the finite rational expression, including the analogous average kernel functions for alternating and symmetric matrices. For the symmetric version we specify the hypothesis on the residue characteristic. The class-size theorem itself is unrestricted.

\subsection{Poles and abscissae}

Let $K_k(q)=P_{\G,k}(q,1)$. Over a compact discrete valuation ring with residue cardinality $q$, and over the integers $\Ocal_K$ of a number field $K$, respectively, we use
\begin{align}
 Z_{\G,q}(s)&=\sum_{k\ge0}K_k(q)q^{-ks},\label{loc}\\
 Z_{\G,K}^{\rm glob}(s)&=\sum_{0\ne\mathfrak a\subseteq\Ocal_K}
  \frac{\#\{\text{classes in }\calG_\G(\Ocal_K/\mathfrak a)\}}
       {(\mathrm N\mathfrak a)^s}.\label{glob}
\end{align}
In the global sum we take integral ideals and assign the coefficient one to the unit ideal. Use the homogeneous concave function $f(b)=|b|-h(b)$ and put
\[
 L=\max_{b\in[0,1]^V}f(b),\qquad
 D_k=\max_{b\in\{0,\dots,k\}^V}f(b).
\]
Write $\mathcal P$ for the polytope of maximizers in the unit cube and $a_k$ for the number of maximizing integer vectors at level $k$.

\begin{thm}[Leading poles]\label{intro:leading}
The rightmost real pole of \eqref{loc} is $m+L$, of order $1+\dim\mathcal P$. Let $\ell$ be any positive integer such that $\ell\mathcal P$ contains a lattice point. Put
\[
 A=\max_{1\le k\le\ell}\frac{D_k+1}{k},\qquad
 J=\{k\ge1:D_k+1=kA\}.
\]
The global abscissa of convergence in \eqref{glob} equals $m+A$. The function has a pole of order $\sum_{k\in J}a_k$ there. The set $J$ is nonempty and contained in $\{1,\ldots,\ell\}$.
\end{thm}

The real and integer optimizations need not agree at level one. In fact a small collection of weighted graph operations gives the following examples.

\begin{thm}[Fractional denominators]\label{intro:denom}
Let $d\ge1$ and choose $D=2^{d+1}$ or $D=2^d+1$. There are connected simple graphs $\G$ and $\Delta$ on $6+5d$ and $2(6+5d)$ vertices, respectively, for which
\[
 \begin{array}{ll}
   \G:&\text{rightmost local real pole } |E(\G)|+2-1/D,\\
   \Delta:&\text{global abscissa } |E(\Delta)|+4-1/D .
 \end{array}
\]
These fractions have exact denominator $D$. In particular the prime divisors of the denominators are unbounded.
\end{thm}

The case $D=4$ gives $63/4$ locally and $131/4$ globally. We give it separately to exhibit all the probabilities in a certificate of optimality. Section~\ref{sec:global} also determines an asymptotic for the summatory class numbers.

\subsection{Relation to earlier work}

The group construction belongs to the graph and alternating-form correspondence discussed in \cite{HeQiao,LiQiao}. We use the ring-valued conventions of Rossmann and Voll \cite{RV} and Rossmann \cite{Ross}. See also O'Brien and Voll \cite{OBV} on enumerating classes and characters of $p$-groups. Our character argument uses a complex twisted group algebra and includes residue characteristic two without dividing the commutator by two.

Rossmann \cite[Question 1.10]{Ross} asks about the dependence of the degree counts on the field size. Ferudun \cite{Fer} gives a bipartite example with a degree-$p^3$ count depending on $p$ modulo three, treats small ranks and discusses a route to non-PORC behaviour via realization spaces. The small field cases are included below to isolate what is needed for the ring theorem. For the distinction between PORC and more general behaviour in different group enumeration problems see \cite{Evseev,duVL}.

The signed construction is closely related to the universality of point counts in the work of Belkale and Brosnan \cite{BB}, and to incidence constructions such as \cite{LeeVakil}. Our task requires all finite fields, precise multiplicities and a fixed rank. We allow marked objects to coincide whenever no incidence condition forbids this. Two transverse hyperplanes bring the projective plane into alternating rank four. A distinguished submatrix then forces a reduction to the residue field at arbitrary length. For related rank enumerators with rectangular support see \cite{KLM,LM}.

On the class side, Rossmann and Voll \cite[Theorem A]{RV} prove uniform rationality. Their Theorems E and F establish positivity and integrality statements for cographs. They also note a half-integral local pole for a general graph. Our forest argument starts from the same minors described combinatorially in \cite[Theorem 6.1 and Corollary 6.2]{Joins}. We give their simple-graph description directly. Optimizing over the minors at the given valuations yields \eqref{main:P}.

Theorems~\ref{intro:forest}--\ref{intro:denom} address Questions 1.7 and 1.8 of \cite{RV}. They give positivity for every simple graph and a finite combinatorial formula for both signs. They give negative answers to the two integrality questions. The expression for the full class-size series also answers the higher-level enumeration problem of \cite[\S8.4]{Ross}. The distinction between a rational expression for the series and a separate recipe at each level is pertinent here, as the discussion in \cite[Remark 12.2]{Joins} makes clear.

\section{Two contractions of the commutator}\label{sec:comm}

A useful feature of \eqref{law} is that it works unchanged for rings in which $2$ is a zero divisor. Write $B(x,y)=(x_u y_v)_{u\to v}$. Associativity is the identity
\[
 B(x,y)+B(x+y,t)=B(x,y+t)+B(y,t).
\]
The identity is $(0,0)$ and the inverse of $(x,z)$ is $(-x,-z+B(x,x))$. Reversing one edge changes the contribution $x_u y_v$ to $x_v y_u$. The coordinate change $z_e\mapsto x_u x_v-z_e$ intertwines the two laws, since
\[
 (x_u+y_u)(x_v+y_v)-x_u y_v
 =x_u x_v+y_u y_v+y_u x_v .
\]
Thus the graph requires no orientation as additional data.

\subsection{The vertex variable}

Write $Z=\{0\}\times R^E$. This is a central subgroup and the quotient by it is the additive group of $R^V$. We do not require $Z$ to be the full centre. In particular, isolated vertices cause no changes to the next arguments. Define
\[
 C_x(y)=B(x,y)-B(y,x)=(x_u y_v-x_v y_u)_{u\to v}.
\]
The commutator $ghg^{-1}h^{-1}$ for $g=(x,z)$, $h=(y,w)$ is $(0,C_x(y))$. The possible differences between the central coordinates of conjugates of $g$ are precisely $\im C_x$. Thus over $x$ there are
\begin{equation}\label{eq:fibre}
 \frac{q^{km}}{|\im C_x|}\quad\text{classes, each of size }|\im C_x|.
\end{equation}
Every finite $R$-module has cardinality a power of $q$, since its simple factors are copies of $R/\m$. We denote the base-$q$ logarithm of this cardinality by $\ell_R$ and refer to it as length. We use the image length of a matrix, $\ell_R(\im M)$, always on column vectors.

\subsection{The edge variable}

Let $\lambda\in R^E$. Define $A_\lambda$ by
\[
 x^{\trp} A_\lambda y=\lambda\cdot C_x(y).
\]
It is alternating, meaning skew-symmetric with diagonal zero, also in characteristic two. The independent entries range freely over the edges and vanish elsewhere. A matrix supported on a graph is allowed to have additional zero entries on its edges.

Fix a complex additive character $\psi$ of $R$ nontrivial on $\m^{k-1}$. Such a character exists because characters of a finite abelian group separate points. Every nonzero ideal contains $\m^{k-1}$, so the only ideal in its kernel is zero. In particular all the characters of $Z$ are given uniquely by
\[
 (0,z)\longmapsto\psi(\lambda\cdot z),\qquad \lambda\in R^E.
\]
Indeed, for nonzero $\lambda$ the values of $\lambda\cdot z$ form a nonzero ideal. This proves injectivity, and the two indexing sets have the same cardinality. This is the generating-character property of finite Frobenius rings in the chain case, cf.\ \cite{Nik}.

\begin{lem}[Paired elementary divisors]\label{lem:paired}
An alternating matrix over $R$ is congruent to a direct sum of zero blocks and blocks
\[
 \begin{pmatrix}0&\pi^a\\ -\pi^a&0\end{pmatrix},
 \qquad 0\le a<k.
\]
In particular its image length is twice the sum of $k-a$ over the nonzero blocks.
\end{lem}

\begin{proof}
For a nonzero matrix move an entry generating the largest of its entry ideals to position $(1,2)$ and scale a basis vector by a unit to obtain $\pi^a$. Every entry in the first two rows is a multiple of $\pi^a$. To each remaining basis vector add multiples of the first two to make both its pairings with those vectors zero. The resulting change of basis is invertible, regardless of the possible nonuniqueness of the multiples. The restriction to the remaining span is alternating. Induction finishes the reduction. The ideal $(\pi^a)$ has cardinality $q^{k-a}$.
\end{proof}

For a rectangular matrix the independent row and column operations with a pivot of least valuation give a diagonal matrix with nonzero entries of the form $\pi^a$. This follows by clearing the pivot column and then the pivot row, and continuing on the smaller matrix. A rectangular matrix and its transpose therefore have the same image length.

\begin{prop}[Central characters]\label{prop:degree}
Let $N_i(\G,R)$ count $\lambda\in R^E$ with $\ell_R(\im A_\lambda)=2i$. Every complex irreducible character of $\calG_\G(R)$ has degree a power of $q$. For $2i\le kn$ one has
\begin{equation}\label{eq:degree}
 c_i(\G,R)=q^{kn-2i}N_i(\G,R),
\end{equation}
and both counts vanish if $2i>kn$.
\end{prop}

\begin{proof}
The subgroup $Z$ acts by scalars on any irreducible representation. Fix these scalars using $\lambda$ and form the quotient of the complex group algebra in which all elements of $Z$ act by the specified character. This algebra has basis $e_x$, $x\in R^V$, from the coset representatives $(x,0)$. Indeed the group algebra is free on them over $\C[Z]$. Its multiplication after taking the quotient is
\[
 e_xe_y=\psi(\lambda\cdot B(x,y))e_{x+y},
 \qquad e_xe_y=\psi(x^{\trp}A_\lambda y)e_ye_x.
\]
All $e_x$ are units. Conjugation by these units is diagonal on the indicated basis. Its common fixed space has basis $e_x$ for $x\in\ker A_\lambda$, since the possible values of a nonzero row applied to $y$ form a nonzero ideal. This space is precisely the centre of the quotient algebra.

Write $r=\ell_R(\im A_\lambda)$. The centre has dimension $q^{kn-r}$. Taking representatives modulo $\ker A_\lambda$ among the basis units proves that the algebra is free of rank $q^r$ over its centre. Indeed each such unit times the central basis spans exactly the basis elements in one coset. By Maschke's theorem the quotient algebra is semisimple, and the complex semisimple algebra structure theorem decomposes it into full matrix algebras \cite{Serre}. There are $q^{kn-r}$ of them. Multiplication by a primitive central idempotent shows that each summand has dimension $q^r$ by this freeness. Its simple module has dimension $q^{r/2}$. Apply Lemma~\ref{lem:paired} and sum over the central characters.
\end{proof}

\begin{cor}[Bipartite support]\label{cor:rect}
For a bipartite graph with fixed sides, $N_i$ counts rectangular matrices of image length $i$ supported on its allowed cells.
\end{cor}

\begin{proof}
Orient every edge from the first side to the second. Then
\[
 A_\lambda=\begin{pmatrix}0&M\\-M^{\trp}&0\end{pmatrix}.
\]
The two output summands are independent and have equal length.
\end{proof}

\subsection{The common total}

The number of pairs $(x,\lambda)$ such that $A_\lambda x=0$ equals both
\[
 \sum_\lambda|\ker A_\lambda|
 \quad\text{and}\quad
 \sum_x q^{km}/|\im C_x|.
\]
For the second expression use $A_\lambda x=-C_x^{\trp}\lambda$ in matrix notation and equality of image lengths under transpose. Consequently
\begin{equation}\label{eq:balance}
 \sum_i c_i(\G,R)=K_k(q).
\end{equation}
Here the right side denotes the class number, whose uniformity in $R$ will follow from Theorem~\ref{intro:forest}. There is a second identity
\begin{equation}\label{eq:squares}
 \sum_i q^{2i}c_i(\G,R)=q^{k(n+m)},
\end{equation}
since the sets of labels counted by $N_i$ partition $R^E$. This is the degree-square identity in the present coordinates. It supplies another restriction on the variation of the character counts with $q$.

\section{Low degrees over finite fields}\label{sec:low}

Over $R=\F_q$ image length is ordinary rank. For alternating matrices, requiring certain entries to vanish has a direct interpretation as orthogonality of vectors. For rectangular matrices it becomes incidence of points and hyperplanes. We need the multiplicities of both descriptions.

\begin{lem}[Gram lists and factorizations]\label{gram}
Let $W$ be a fixed symplectic space of dimension $2i$ over $\F_q$.
\begin{enumerate}
\item The Gram matrices of spanning lists of $n$ vectors in $W$ are precisely the alternating $n$ by $n$ matrices of rank $2i$. Each such matrix is realized by $|\Sp_{2i}(q)|$ lists.
\item The evaluation matrices of a spanning list of vectors in $\F_q^i$ and a spanning list of linear forms on $\F_q^i$ are precisely the rectangular matrices of rank $i$ of the given format. Each has $|\GL_i(q)|$ realizations.
\end{enumerate}
All labels in these statements are ordered. Repetitions and zero vectors are allowed.
\end{lem}

\begin{proof}
An alternating form on the coordinate space gives a nondegenerate alternating form on the quotient by its radical. For rank $2i$ this quotient is isometric to $W$ by Lemma~\ref{lem:paired} over the field. The images of the coordinate vectors give a spanning list. Conversely its Gram matrix recovers all linear dependencies, since a combination pairing to zero with every member of a spanning list vanishes. The linear map taking one realizing list to another is consequently well defined, bijective and isometric. It is unique and every isometry yields another list.

For the rectangular assertion take the row space as the vector space and the coordinate evaluations as the linear forms. They span the dual, since the common kernel is zero. A spanning family of linear forms also recovers all dependencies among given vectors, so the change of basis between two realizations is again unique. The forms transform by its inverse.
\end{proof}

The following small observation will justify polynomial division here and over rings.

\begin{lem}[Integral quotient]\label{division}
Suppose $P,D\in\Z[X]$, $D$ is monic and $P(q)/D(q)$ is integral on an unbounded set of positive integers at which $D$ is nonzero. Then $D$ divides $P$ in $\Z[X]$.
\end{lem}
\begin{proof}
Divide by the monic polynomial over $\Z$. The remainder divided by $D$ tends to zero along the set and takes integral values there. Hence the remainder has infinitely many roots.
\end{proof}

\subsection{Rank two in the alternating case}

Clearly $N_0=1$ over any of our rings. For $N_1$ over a field, take a symplectic plane and fix the support $S$ of the nonzero vectors in a spanning list. The perpendicular of a line in the plane is the same line, including in characteristic two. Thus the corresponding projective points are constant on connected components of the complement of the induced graph $\G[S]$. The complement here is taken on $S$. Let $d(S)$ be its number of connected components. For $S\ne\varnothing$ the number of spanning assignments on this support is
\[
 (q-1)^{|S|}\big((q+1)^{d(S)}-(q+1)\big).
\]
There are $q+1$ lines and every nonzero representative of a line is permitted. Spanning fails precisely for a constant line assignment. No inequality constraints are imposed on pairs of components.

The denominator from Lemma~\ref{gram} is $|\Sp_2(q)|=q(q^2-1)$, by choosing one nonzero vector and then a partner with pairing one. Thus
\begin{equation}\label{rankone}
 N_1(\G,\F_q)=
 \frac{\sum_{\varnothing\ne S\subseteq V}
 (q-1)^{|S|}\big((q+1)^{d(S)}-(q+1)\big)}{q(q^2-1)}.
\end{equation}
This belongs to $\Z[q]$ by Lemma~\ref{division}.

In fact the summands after division already belong to $\N[q-1]$. If $d=d(S)\ge2$, the summand equals
\[
 (q-1)^{|S|-1}\frac{(q+1)^{d-1}-1}{q}
  =(q-1)^{|S|-1}\sum_{j=0}^{d-2}(q+1)^j.
\]
This proves positivity at the first nonlinear degree. For instance a single edge on two vertices has $N_1=q-1$, and attaching any number of isolated vertices leaves $N_1$ unchanged. Formula~\eqref{eq:degree} accounts for the extra linear characters of the isolated factors.

\subsection{Rank two on a rectangular board}

Let $U$ and $W$ denote the row and column labels, respectively. Count rank-two matrices supported on the bipartite graph with these sides. Use Lemma~\ref{gram} with vectors of dimension two and their dual. Fix the nonempty supports $S\subseteq U$ and $T\subseteq W$ of the nonzero vectors and forms. Associate to each nonzero vector its line and to a nonzero form the line on which it vanishes. For every forbidden cell in $S\times T$, the two lines must be equal. These are all the conditions imposed before requiring spanning.

Write $\mathcal E$ for the equivalence relation generated by those equalities on $S\amalg T$. For $I\subseteq\{1,2\}$ add all equalities within $S$ if $1\in I$ and all equalities within $T$ if $2\in I$. Write $d_I$ for the number of classes of the enlarged relation. The number of assignments of lines which span on both sides is
\[
 H_{S,T}(q)=\sum_{I\subseteq\{1,2\}}(-1)^{|I|}(q+1)^{d_I}.
\]
Indeed the bad events are that the rows use only one line and that the columns use only one kernel line. For the latter event all forms would lie in the same line of the dual. Inclusion-exclusion gives the formula even if it is already impossible to span one side.

It follows that for bipartite graphs
\begin{equation}\label{rectangular}
 N_2(\G,\F_q)=
 \frac{\sum_{S,T\ne\varnothing}(q-1)^{|S|+|T|} H_{S,T}(q)}
 {(q^2-1)(q^2-q)} ,
\end{equation}
where both supports must be nonempty. The denominator is $|\GL_2(q)|$, so Lemma~\ref{division} gives a polynomial in $\Z[q]$. This completes the field calculation below the thresholds.

\subsection{The reverse point-count statement over fields}

For any graph and $i>0$, the entries of $A_\lambda$ are integral linear forms in the edge labels. Let $Y_j\subseteq\mathbb A^m_\Z$ be the closed subscheme defined by its minors of size $j+1$. Then for $2i\le n$,
\[
 c_i(\G,\F_q)=q^{n-2i}
 \bigl(\#Y_{2i}(\F_q)-\#Y_{2i-1}(\F_q)\bigr).
\]
We use the empty list of minors for a size larger than $n$. In particular, at fixed index the functions on the left are no more general over fields than polynomial combinations of affine point counts. Theorem~\ref{intro:characters} gives the converse in the sense of signed combinations and an explicitly invertible multiplier at each prime power.

\section{Low degrees over chain rings}\label{sec:chain}

We next isolate precisely how much of a matrix of small image length can lie outside the socle. For the character classification the extra terms at the threshold must be polynomial for \emph{individual} graphs. The signed universality argument later will only need a special type of specified submatrix.

\subsection{Removing a common power of the maximal ideal}

Put $R_h=R/\m^h$ for $1\le h\le k$. Multiplication by $\pi^{k-h}$ induces an isomorphism of $R$-modules
\[
 R_h\xrightarrow{\ \sim\ }\m^{k-h}.
\]
A matrix with entries in $\m^{k-h}$ therefore gives a matrix over $R_h$ with exactly the same support and image length. The image correspondence follows by reducing the input onto $R_h$ and applying this isomorphism to each output coordinate. It is an identification of modules, with no choice of a residue field inside $R$.

Call a matrix over $R_h$ primitive if one entry is a unit. Each nonzero matrix over $R$ is obtained uniquely from a primitive matrix at one of the lengths $h\le k$ by the indicated identification. Define its \emph{effective length} to be this $h$. For an alternating matrix contributing to $N_i$, one paired block has parameter $a=0$ at effective length, so $h\le i$. For a bipartite matrix the rectangular pivot of length $h$ gives the same conclusion.

\begin{prop}[Stabilization]\label{stab}
For $i>0$, $N_i(\G,R)$ is the sum, over $1\le h\le\min(k,i)$, of the primitive counts contributing to index $i$ over $R_h$. For $k\ge i$,
\[
 c_i(\G,R)=q^{(k-i)n} c_i(\G,R_i).
\]
In particular $c_1(\G,R)=q^{(k-1)n}c_1(\G,\F_q)$.
\end{prop}
\begin{proof}
The support condition is a set of required zeros and survives the identifications. Apply \eqref{eq:degree}, with the convention that an impossible length gives count zero. For $n<2$ the nonzero indices are all impossible.
\end{proof}

\subsection{One primitive rectangular pivot}

For a bipartite graph, at effective length $h=i$ we want primitive rectangular matrices of image length exactly $h$. Choose a unit entry and use it as the pivot. After row and column clearing, the rest of the matrix must vanish, since the pivot itself has image length $h$. Thus the original matrix has the form $uv^{\trp}$ with $u$ and $v$ primitive vectors over $R_h$. Conversely every such product has the required length. Two representations of a fixed product differ by a scalar unit, acting inversely on the factors. Indeed at a unit entry both factors have unit coordinates. The corresponding row and column recover both factors once one of those coordinates is prescribed.

For $0\le a\le h$ define
\[
 t_h(a)=
 \begin{cases}
 (q-1)q^{h-a-1}&a<h,\\
 1&a=h.
 \end{cases}
\]
This counts elements of valuation $a$, using valuation $h$ for zero. Index the coordinates of $u$ by $U$ and those of $v$ by $W$. With $\alpha,\beta$ their valuation vectors we obtain the primitive count
\begin{equation}\label{prodcount}
 \frac{1}{(q-1)q^{h-1}}
 \sum_{\alpha,\beta}\ \prod_{u\in U}t_h(\alpha_u)
                      \prod_{v\in W}t_h(\beta_v).
\end{equation}
The constraints are
\[
 \min\alpha=\min\beta=0,\qquad
 \alpha_u+\beta_v\ge h\quad\text{for every forbidden }(u,v).
\]
For empty sides the count is zero. The denominator divides the numerator termwise, since a zero valuation supplies one full unit factor.

This completes the bipartite case below the threshold. At index two the only additional effective length after the residue field is $h=2$, handled by \eqref{prodcount}. At index three it also deals with $h=3$. We treat $h=2$ for index three separately.

\subsection{One alternating block at length two}

Suppose $\G$ is arbitrary. At index two the contribution from $h=2$ consists precisely of alternating matrices over $R_2$ with a single nonzero paired block and that block a unit. Such matrices are exactly the Gram matrices of lists spanning $R_2^2$ for the determinant pairing. In one direction use Lemma~\ref{lem:paired} and its change of basis. In the other direction a spanning list contains two vectors forming a basis, by reduction modulo the maximal ideal. Against this pair one can express all other columns by linear combinations. A congruence then splits off the unit block with zero remainder.

Two spanning lists realizing the same matrix differ by a unique member of $\mathrm{SL}_2(R_2)$, where $\mathrm{SL}_2$ is the group of determinant-one matrices. Indeed the kernel of the matrix gives the complete relations among the list, by perfection of the determinant pairing. The change of basis preserves determinants. Its group order equals
\[
 (q^4-q^2)q^2.
\]
There are $q^4-q^2$ primitive first vectors and the equation fixing the determinant of the second has $q^2$ solutions.

For clarity, a projective line in the module $R_2^2$ here means a free rank-one direct summand. Reduction to a given line of $\F_q^2$ has exactly $q$ such lifts. To see this, lift a residue basis adapted to the line. The first coordinate of a primitive representative reducing into the line is a unit, and normalizing it to one leaves a second coordinate in the maximal ideal. Each lifted line has $q(q-1)$ primitive generators.

Partition the vertices into three kinds. Let $S$ index the primitive vectors, $T$ the nonzero vectors in $\m R_2^2$, and the remaining vertices the zeros. The vectors at $T$ are identified with nonzero residue vectors. The edge constraints are as follows.
\begin{itemize}
\item A forbidden pair in $S$ requires equality of the two lifted lines. This follows by making the first vector a coordinate vector and taking the determinant.
\item A forbidden pair between $S$ and $T$ requires equality of the two residue lines.
\item Every pair within $T$ has zero determinant, since $\m^2=0$ in $R_2$.
\end{itemize}

Require $S\ne\varnothing$. Let $u$ count components of the graph of forbidden pairs on $S$. Give each of these components one residue line and each member of $T$ one residue line. Impose the equalities between the two kinds as just described. Write $v$ for the number of resulting equivalence classes, and $v'$ for that number after also identifying all components coming from $S$. Spanning is equivalent to using at least two residue lines on $S$. Thus this partition contributes
\begin{equation}\label{eq:two}
 q^u\bigl((q+1)^v-(q+1)^{v'}\bigr)
 \big(q(q-1)\big)^{|S|}(q-1)^{|T|}
\end{equation}
lists. In particular there is one choice of lifted line per original component on $S$, even if additional residue equalities are imposed through $T$. The $q^u$ factor would generally be wrong if those components were merged before lifting.

Sum \eqref{eq:two} over partitions and divide by $|\mathrm{SL}_2(R_2)|$. This gives a polynomial by Lemma~\ref{division}. All arguments work also when a residue lift cannot be chosen additively.

\subsection{Two rectangular pivots of unequal length}

The final case needed for the threshold correction is a primitive rectangular matrix of image length three over $R_2$. Its nonzero elementary divisors have lengths two and one. This is the only case in the calculation in which a residual rank condition interacts with the lifting of the primitive pivot.

\begin{lem}\label{twoone}
For any board of allowed cells, the number of primitive matrices supported on the board over $R_2$ with image length three is a polynomial in $q$, independent of the ring of length two.
\end{lem}

\begin{proof}
The reduction of the matrix has rank one. Write $S,T$ for the row and column supports of this rank-one matrix. They are nonempty and $S\times T$ must be allowed. Fix a row $u_0\in S$ and a column $v_0\in T$ by a deterministic convention, for example taking the first of each. The entry $a$ at their intersection is a unit. Denote the pivot column by $r$ and the pivot row by $c$, so $r_{u_0}=c_{v_0}=a$.

By clearing the pivot there is a unique expression
\begin{equation}\label{lifting}
 M_{uv}=r_uc_v/a+\pi B_{uv},\qquad
 B_{u_0v}=B_{uv_0}=0
\end{equation}
where $B$ is a matrix over $\F_q$ and $\pi B$ uses the module isomorphism onto the maximal ideal. The image length is exactly three if and only if $B$ has rank one. Write $B_{uv}=x_u y_v$ with residue vectors of nonempty supports $U'$ and $W'$ missing $u_0$ and $v_0$ respectively. There is a multiplicity of $q-1$ from this factorization.

There are $(q(q-1))^{|S|+|T|-1}$ choices of the unit entries of $r$ and $c$. The other entries have the form $\pi R_u$ for $u\notin S$ and $\pi C_v$ for $v\notin T$, with $R_u,C_v\in\F_q$. Write bars for reduction. Put
\[
 X_u=\frac{x_u}{\bar r_u}\ (u\in S),\qquad
 Y_v=\frac{y_v}{\bar c_v}\ (v\in T).
\]
These changes of variables preserve the prescribed supports. We list all zero constraints coming from forbidden cells.

\begin{enumerate}
\item If $u\notin S$ and $v\notin T$, we need $x_u y_v=0$. Discard the support choice if both are prescribed nonzero.
\item Fix $u\notin S$ and consider the forbidden columns $v\in T$ in its row. Each such column gives
\[
 R_u=-\bar a x_u Y_v .
\]
If there are none, $R_u$ is free with $q$ choices. Otherwise $R_u$ is determined. Consistency imposes equality among the indicated $Y_v$ precisely when $x_u\ne0$.
\item For $v\notin T$, each forbidden row $u\in S$ gives
\[
 C_v=-\bar a X_u y_v .
\]
With no such row there are $q$ choices. Otherwise $C_v$ is determined and the indicated $X_u$ must be equal if $y_v\ne0$.
\end{enumerate}

There are no forbidden cells in $S\times T$. Cells in the pivot row or column are already included because $x_{u_0}=y_{v_0}=0$. Every remaining condition on the rescaled vectors is an equality or a prescription of vanishing or nonvanishing. If a class of equal entries meets both prescriptions, the contribution is zero. Otherwise one gets $q-1$ choices for each nonzero class and one for a zero class. Nonzero entries of $x$ outside $S$ and of $y$ outside $T$ each have $q-1$ independent choices. The free entries counted above are independent as well.

Consequently each support selection contributes a polynomial before division by $q-1$. Conversely all choices counted in this way give matrices with the specified reduction and image length, since this is exactly the pivot construction \eqref{lifting}. The only multiplicity left is the factorization multiplicity. Apply Lemma~\ref{division} to the total.
\end{proof}

\begin{rem}
The disjointness of the two outside sets of variables is useful here. For example a forbidden cell outside both supports could in principle constrain $R_u C_v$. In length two its coefficient is $\pi^2=0$, which is why the two systems of equalities separate. We make no general assertion about such a separation at larger length.
\end{rem}

\begin{proof}[Proof of Theorem~\ref{intro:characters}, parts 1 and 3]
The level-one calculations are \eqref{rankone} and \eqref{rectangular}. At index zero the value is $q^{kn}$. At positive indices use Proposition~\ref{stab}. For arbitrary graphs the only higher-length correction at index two is \eqref{eq:two} divided as above. For bipartite graphs the additional effective lengths at indices two and three are covered by \eqref{prodcount} and Lemma~\ref{twoone}.

Multiplication by $q^{kn-2i}$ gives \eqref{eq:degree} whenever $kn\ge2i$. For the contribution from the socle, this gives $q^{(k-1)n}$ times the field character count. If $n<2i$ the socle contribution is zero, and if $kn<2i$ the entire count is zero. Thus no negative powers of $q$ enter the polynomial corrections.
\end{proof}

\section{Encoding affine equations in a plane}\label{sec:incidence}

We turn to the positive construction behind \eqref{intro:identity}. Two features of the incidence problem are important. The labels of points and lines are ordered, so we do not divide by automorphisms of the configuration. And unless explicitly required, two labelled points need not be distinct. These conventions allow arithmetic operations to have exactly one extension even on special values such as zero and one.

\subsection{Frames and prescriptions}

A prescription consists of finitely many point labels and line labels in $\PP^2$, with some pairs marked incident and some marked nonincident. The remaining pairs are unrestricted. A realization over a field is an assignment of rational points and rational projective lines satisfying exactly the required tests, allowing additional unspecified incidences. We will distinguish three points $P_1,P_2,P_3$, three lines $H_1,H_2,H_3$ and a fourth point $U$. Impose
\begin{equation}\label{frame}
 P_a\in H_b\quad (a\ne b),\qquad
 P_a\notin H_a,\qquad U\notin H_a\quad (1\le a\le 3).
\end{equation}
The vector representatives of the three points are independent, since the matrix of evaluations by the three line representatives is diagonal with nonzero diagonal. Thus the lines are precisely their dual coordinate lines. All three coordinates of $U$ are nonzero in such a basis.

The group $\PGL_3$ acts simply transitively on the frames \eqref{frame}. Indeed after making the first three points the coordinate points, the remaining freedom is a diagonal matrix modulo scalars, and taking $U$ to $[1:1:1]$ uses this freedom uniquely. Fix this normalized frame and write
\[
 X_\infty=P_1=[1:0:0],\quad Y_\infty=P_2=[0:1:0],\quad
 O=P_3=[0:0:1].
\]
The three lines are the vertical axis, horizontal axis and line at infinity in that order. Use affine coordinates with last coordinate one.

\subsection{The arithmetic operations}

All joins in the construction are joins of two distinct points. They can be imposed by adding one line label with the two incidences. Dually the intersection of distinct lines is imposed by adding one point with two incidences. In verifying uniqueness it matters that each pair is distinct for every input in every field.

First join $U$ to $Y_\infty$ and intersect with the horizontal axis to produce $E=(1,0)$. The horizontal through $U$ gives $F=(0,1)$ by the dual construction with $X_\infty$ and the vertical axis. The point $D$ at infinity of $EF$ is $[1:-1:0]$. It is on neither axis. This is still true when $-1=1$.

A variable is a point on the horizontal axis off $H_3$. Thus each scalar $a$ corresponds to exactly one possible point $(a,0)$. Joining this point to $D$ and intersecting the vertical axis transfers it to $(0,a)$. The operation in the reverse direction uses the same $D$. Both intersections are unique, since the chosen direction is neither horizontal nor vertical.

For addition, the vertical through $(a,0)$ and horizontal through $(0,b)$ meet at $(a,b)$. Joining to $D$ and intersecting the horizontal axis gives $(a+b,0)$. For multiplication let $D_b$ be the point at infinity of the line from $E$ to $(0,b)$. These two points have distinct first coordinates. Its direction can be represented by $(1,-b)$, so the line through $(a,0)$ with this direction meets the vertical axis at $(0,ab)$. Transfer the latter point back to the horizontal axis. In particular when $b=0$, the parallel is horizontal and its intersection with the vertical axis is still unique.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=.87,font=\small]
 \begin{scope}
 \draw[edge,->](-.4,0)--(5,0);
 \draw[edge,->](0,-.4)--(0,3.65);
 \draw[aux](1.45,0)--(1.45,2.1)--(0,2.1);
 \draw[support](-.05,3.6)--(3.85,-.3);
 \node[dot,label=below:$a$] at (1.45,0){};
 \node[dot,label=left:$b$] at (0,2.1){};
 \node[dot,label=above right:{$(a,b)$}] at (1.45,2.1){};
 \node[unit,label=below:$a+b$] at (3.55,0){};
 \node at (2.1,-1.05){Addition};
 \end{scope}
 \begin{scope}[xshift=7cm]
 \draw[edge,->](-.4,0)--(5,0);
 \draw[edge,->](0,-.4)--(0,3.65);
 \draw[aux](-.15,1.66)--(2.13,-.15);
 \draw[support](-.15,2.94)--(3.75,-.15);
 \node[dot,label=below:$1$] at (1.94,0){};
 \node[dot,label=left:$b$] at (0,1.54){};
 \node[dot,label=below:$a$] at (3.56,0){};
 \node[unit,label=left:$ab$] at (0,2.82){};
 \node at (2.1,-1.05){Multiplication};
 \end{scope}
\end{tikzpicture}
\caption{The two constructions in the normalized affine chart. Parallelism means incidence with a common labelled point at infinity. Only incidences and nonincidences enter the count.}\label{fig:inc}
\end{figure}

Equality of two represented scalars is imposed by requiring the first point to lie on the vertical through the second. All tests are now of the permitted form. In particular, no division by an input variable occurs. The diagrams in Figure~\ref{fig:inc} describe the operations in a familiar chart but impose no order or positivity conditions on the field.

\begin{lem}[An exact incidence count]\label{lem:inc}
For every affine scheme $Y$ of finite type over $\Z$ there is a prescription $\mathcal I$ extending \eqref{frame} which, over every field $F$, has exactly one realization in a given frame for each point of $Y(F)$ and no others. In particular the unrestricted count over $\F_q$ is
\[
 |\PGL_3(q)|\,\#Y(\F_q).
\]
\end{lem}

\begin{proof}
Choose a presentation by finitely many variables and integer equations. Split each equation into an equality between two polynomials with nonnegative integer coefficients. The points $O$ and $E$ give the constants zero and one. Evaluate the two sides by additions and multiplications and impose the final equality. Each new label after the variables is uniquely determined, as just checked. Conversely every realization has precisely the values prescribed by those operations and hence comes from a solution. Transport to an arbitrary frame by the unique projectivity. Counting the frames gives the last assertion.
\end{proof}

In this lemma, the word scheme only specifies the allowable input. Our conclusion concerns its field-valued points. We make no assertion that the construction remembers the nilpotent structure over an arbitrary base. It is important below to distinguish $\#Y(\F_q)$ in \eqref{intro:identity} from the potentially different $\#Y(R)$.

\subsection{A constrained frame for rank four}

We shall also count frames in a three-dimensional vector space $H$ with a specified two-dimensional subspace $W$ and a complementary line $D_0$. Require in addition that $P_1$ lie in $\PP(W)$ and $H_1$ be defined by a form vanishing on $D_0$. In particular $H_1$ is one of the lines through $\PP(D_0)$.

\begin{lem}[Restricted frames]\label{framerestrict}
Under these added requirements the number of realizations of $\mathcal I$ is
\[
 q^2(q^2-1)^2\,\#Y(\F_q).
\]
\end{lem}

\begin{proof}
Choose $P_1$ in $q+1$ ways, then $H_1$ in $q$ ways. Among the $q+1$ lines through $\PP(D_0)$, exactly one also contains $P_1$. Choose $P_2$ and $P_3$ as distinct points of $H_1$ in $(q+1)q$ ways. This fixes the other two lines and leaves $(q-1)^2$ possible fourth points. The product is $q^2(q^2-1)^2$. Apply the fixed-frame assertion in Lemma~\ref{lem:inc}.
\end{proof}

\section{A uniform identity at every level}\label{sec:uni}

The next observation explains the restricted frame. A collection of nonzero entries need not be a collection of units. Forcing enough nonzero entries in independent blocks instead forces them to be as small as possible in image length. The needed subgroup of the ring is its socle $S_R=\m^{k-1}$.

\begin{lem}[A submatrix of minimum possible image length]\label{socle}
Suppose a matrix $M$ over $R$ has a square submatrix of order $s$ with exactly one nonzero entry in each row and column. If $\ell_R(\im M)=s$, then all entries of $M$ belong to $S_R$. After identifying $S_R$ with $\F_q$ by multiplication by $\pi^{k-1}$, the resulting field matrix has rank $s$.
\end{lem}

\begin{proof}
Project the image onto the indicated rows. The specified columns alone contribute the direct sum of $s$ nonzero principal ideals there. Its length is at least $s$, so equality holds. Each ideal has length one and is the socle. The projected image is exactly the sum of these ideals. Projection is injective on the full image since it preserves its length. The maximal ideal kills the projected image, hence kills the image itself by injectivity. Every entry is thus in $\op{Ann}_R(\m)=S_R$. Image length now agrees with rank over $\F_q$.
\end{proof}

The same argument with a submatrix of order $s$ in a matrix of smaller image length shows that no such matrix exists. In the alternating case we use $s=2i$ and the submatrix is the Gram matrix of $i$ mutually perpendicular pairs. In the rectangular case we use $s=i$.

\subsection{Implementing nonzero conditions by signs}

Fix an order on a set of $n$ labels. Suppose that some alternating entries are required to vanish and some to be nonzero, and that certain lists of entries may not vanish simultaneously. We may also have a rectangular support problem, in which case $n$ is the sum of the side sizes. In either case consider the auxiliary count of matrices of the specified image length, namely $2i$ alternating or $i$ rectangular, with all these conditions.

Take one bad event for each required nonzero entry and each forbidden simultaneous vanishing. A bad event always consists solely of zero conditions. For each subset of the bad events add its zero conditions to the original zero conditions, ignoring all other requirements. The result is exactly the support problem for a simple graph, bipartite in the rectangular case. Thus the auxiliary count equals
\begin{equation}\label{ie}
 \sum_{I}(-1)^{|I|}N_i(\G_I,R).
\end{equation}
Here even repeated graphs are allowed to keep their separate signs. The events can intersect, and no independence is assumed.

In particular, all applications of Lemma~\ref{socle} will be to the original auxiliary count. After expanding \eqref{ie}, the required nonzero entries are no longer guaranteed. One cannot replace the rings in the individual summands by their residue fields using that lemma.

\subsection{Alternating forms}

Fix $i\ge2$ and let $l$ be the total number of point and line labels of $\mathcal I$ in Lemma~\ref{lem:inc}. Add $i-2$ ordered pairs of labels, and one ordered pair $u,v$, called the anchors. We use the following requirements on the alternating entries of a matrix on these $l+2(i-1)$ original labels.

\begin{enumerate}
\item In each of the first $i-2$ pairs require a nonzero entry, with all entries between that pair and other labels zero.
\item Require the $u,v$ entry to be nonzero. Every point label must be perpendicular to $u$, and every line label perpendicular to $v$. Here perpendicular means that the corresponding matrix entry is zero.
\item Require $P_1$ also to be perpendicular to $v$, and $H_1$ also to be perpendicular to $u$.
\item Impose all marked incidences by zeros and nonincidences by nonzero entries. Exclude the simultaneous vanishing of each individual point or line row on all the original labels.
\end{enumerate}
Finally add $r$ further labels with no constraints, including no constraints between them and the first $i-2$ pairs. The earlier conditions concern original labels only.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
\node[draw=ink,fill=ink!4,minimum width=3.2cm,minimum height=1cm] (A) at (0,2.1) {$\langle u,v\rangle$};
\node[draw=ink,fill=sea!7,minimum width=3.2cm,minimum height=1cm] (B) at (5.6,2.1) {$W=\langle u,v\rangle^\perp$};
\node[draw=sea,rounded corners,minimum width=3.8cm,minimum height=1cm] (X) at (-.3,-.25) {$u^\perp=\langle u\rangle\oplus W$};
\node[draw=sea,rounded corners,minimum width=3.8cm,minimum height=1cm] (Y) at (5.9,-.25) {$v^\perp=\langle v\rangle\oplus W$};
\draw[edge] (A)--node[above]{$\perp$}(B);
\draw[-{Stealth},edge] (A)--(X);
\draw[-{Stealth},edge] (A)--(Y);
\draw[-{Stealth},support] (B)--(X);
\draw[-{Stealth},support] (B)--(Y);
\draw[{Stealth}-{Stealth},aux] (X)--(Y);
\node[below=2pt of X] {points, $P_1\in\PP(W)$};
\node[below=2pt of Y] {forms, $H_1$ from $W$};
\end{tikzpicture}
\caption{The residual symplectic four-space. The restriction across the two hyperplanes is perfect. The marked representatives inside $W$ pair nontrivially with one another and are perpendicular to both anchors.}
\end{figure}

\begin{thm}[Arbitrary graphs]\label{general}
For $n=l+2(i-1)+r$, the graphs from \eqref{ie} satisfy \eqref{intro:identity} with
\begin{equation}\label{multgen}
 P(q)=q^{l-1+(2i+1)r}(q-1)^{l+i-1}(q^2-1).
\end{equation}
Each graph has vertex connectivity at least $r$.
\end{thm}

\begin{proof}
The first $i-2$ pairs together with $(u,v)$ and $(P_1,H_1)$ give a principal submatrix of order $2i$ with one nonzero entry in each row and column. In particular, conditions 2 and 3 jointly ensure that both off-diagonal blocks between the last two pairs vanish. Apply Lemma~\ref{socle}. The auxiliary count is exactly the count of rank-$2i$ alternating matrices over the residue field with the prescribed requirements. All zero tests and nonzero tests are preserved by the socle identification.

Realize these alternating matrices in a fixed symplectic space of dimension $2i$. The first $i-2$ pairs span a nondegenerate space of dimension $2i-4$. Its orthogonal complement is a symplectic four-space $H_4$, containing all the remaining original vectors. Within $H_4$ the two anchors $u,v$ span a symplectic plane. Write $W$ for its perpendicular in $H_4$. The hyperplanes
\[
 H=u^\perp=\langle u\rangle\oplus W,\qquad
 H'=v^\perp=\langle v\rangle\oplus W
\]
pair perfectly across the symplectic form. Indeed the annihilator of $H'$ in $H_4$ is the line of $v$, whose intersection with $H$ is zero. The same holds with the roles interchanged. We can regard $H$ as the point space of a projective plane and $H'$ as its dual.

The marked point $P_1$ has a representative in $W$. The marked line $H_1$ has a representative in $W\subset H'$, which in the duality means that its defining form annihilates $\langle u\rangle$. The marked incidences therefore impose precisely the constrained frame of Lemma~\ref{framerestrict}. All other point and line vectors are subject only to its incidence prescriptions and nonvanishing. In fact the specified $2i$ vectors already form a basis, so a row zero on original labels is equivalent to a zero vector, even before the additional $r$ vectors are chosen.

For the number of choices of the $i-1$ ordered anchor pairs, prescribe their internal nonzero pairings. Rescaling the second member of each pair gives a partial symplectic basis. The group $\Sp_{2i}(q)$ acts transitively on such bases by completing inside the orthogonal complement, with stabilizer $\Sp_2(q)$ on the remaining plane. Thus the number is
\[
 (q-1)^{i-1}\frac{|\Sp_{2i}(q)|}{|\Sp_2(q)|}.
\]
For each choice, Lemma~\ref{framerestrict} supplies the projective count, with $(q-1)^l$ possibilities for representatives. The last $r$ vectors are free and give $q^{2ir}$ choices. Divide by $|\Sp_{2i}(q)|$ as in Lemma~\ref{gram}. This yields
\begin{align*}
 \sum_I(-1)^{|I|}N_i(\G_I,R)
 &=\frac{(q-1)^{l+i-1}q^{2ir}}{q(q^2-1)}
           q^2(q^2-1)^2\,\#Y(\F_q)\\
 &=q^{2ir+1}(q-1)^{l+i-1}(q^2-1)\,\#Y(\F_q).
\end{align*}
Multiplication by $q^{kn-2i}$ gives \eqref{multgen}, since $n-2i+2ir+1=l-1+(2i+1)r$.

All constraints, even the zero-row events, concern only the original labels. Each of the $r$ additional vertices is adjacent to every other vertex in every graph of \eqref{ie}. After deletion of fewer than $r$ vertices, at least one such vertex remains. This proves the connectivity assertion.
\end{proof}

\subsection{Bipartite support}

Use one row per point and one column per line of $\mathcal I$. Require zeros and nonzeros as prescribed, and no zero row or column on this projective block. Append $i-3$ rows and $i-3$ columns with a diagonal matrix having nonzero diagonal in the new square block. Require the two off-diagonal rectangular blocks to be zero. Finally adjoin $r$ free rows and $r$ free columns. In particular, none of the tests for zero rows or columns uses the free labels.

\begin{thm}[Bipartite graphs]\label{bip}
For $i\ge3$ and $n=l+2(i-3)+2r$ the resulting bipartite graphs satisfy \eqref{intro:identity} with
\begin{equation}\label{multbip}
 P(q)=q^{l-6+(2i+2)r}(q-1)^{l+i-4}.
\end{equation}
Each graph has vertex connectivity at least $r$.
\end{thm}

\begin{proof}
In the rectangular matrix the marked three-by-three evaluation matrix and the added diagonal block together satisfy Lemma~\ref{socle} with $s=i$. Thus the auxiliary matrices of image length $i$ correspond exactly to rank-$i$ matrices over $\F_q$. The block before adjoining free rows and columns has rank at least $i$, and the full rank condition forces equality. In particular the projective block has rank three.

By Lemma~\ref{gram} the projective block has a full factorization of dimension three. A row is zero exactly when its vector is zero, since the columns span the dual. The analogous statement holds for the columns. Lemma~\ref{lem:inc} now counts the projective realizations and we multiply by $(q-1)^l$ to choose vector and covector representatives. Each matrix occurs $|\GL_3(q)|$ times. Hence the number of projective blocks is
\[
 \frac{(q-1)^l|\PGL_3(q)|}{|\GL_3(q)|}\#Y(\F_q)
   =(q-1)^{l-1}\#Y(\F_q).
\]
There are $(q-1)^{i-3}$ choices for the added diagonal. To keep rank $i$ one must add every free row in the old row space, giving $q^{ir}$ choices. Having done so, one must choose the free columns in the enlarged column space, giving another $q^{ir}$ choices. Every extension of rank $i$ arises uniquely in this order. Consequently
\[
 \sum_I(-1)^{|I|}N_i(\G_I,R)
 =q^{2ir}(q-1)^{l+i-4}\#Y(\F_q).
\]
Use \eqref{eq:degree} to get \eqref{multbip}. After deleting fewer than $r$ vertices, at least one free row and at least one free column remain. These are adjacent, and every remaining vertex is adjacent to a member of this pair.
\end{proof}

The two constructions complete the proof of Theorem~\ref{intro:characters}. The estimates on connectivity can be increased without changing the incidence computation. In the bipartite case one may also equalize the two side sizes by adding extra free rows or columns on the smaller side. Each such label contributes $q^i$ to the auxiliary count and a further $q^k$ in the transition to the character count. At length one this multiplies $P(q)$ by $q^{i+1}$ per label.

\section{Arithmetic consequences}\label{sec:arithmetic}

Even among graphs of high connectivity, the signed families imply more than a failure of polynomiality. We first give the elementary example that proves Corollary~\ref{intro:nonporc}, then strengthen it to an infinite-dimensional assertion.

\subsection{One graph and all lengths at the threshold}

Take $Y$ defined by $t^3=2$. Its splitting field over $\Q$ has Galois group $S_3$, since the cubic is Eisenstein at two and its discriminant $-108$ is nonsquare. For every positive integer $M$, the intersection with $\Q(\zeta_M)$, with $\zeta_M$ a primitive $M$-th root of unity, is abelian over $\Q$. Both a three-cycle and the identity restrict trivially to this intersection. Thus each can be realized as an automorphism of the compositum acting trivially on the cyclotomic field. We use here the elementary restriction description for a compositum of two Galois extensions. The image in the product consists of the pairs agreeing on the intersection, by injectivity and the degree formula.

By the Chebotarev density theorem \cite{Cheb}, there are infinitely many primes of each Frobenius type. Outside the finite ramification and discriminant exceptions, trivial cyclotomic action gives $p\equiv1\bmod M$, and the number of solutions is the number of fixed roots. Hence on this single residue class there are infinitely many primes with three solutions and infinitely many with none.

Fix $k$, $i$ and the graph class as in Corollary~\ref{intro:nonporc}. If every graph in \eqref{intro:identity} had a PORC function of $p$, take $M$ a common multiple of the finitely many moduli. On the class of one, the left side agrees eventually with a polynomial. This polynomial has infinitely many zeros but it also takes the nonzero value $3p^{(k-1)n}P(p)$ infinitely often. The contradiction works even for rational functions on the residue classes.

At $i=i_0$, choose a graph with this stronger failure at $k=1$. By Theorem~\ref{intro:characters}(3), if its count at any $k$ agreed with rational functions on residue classes, subtraction of the correction polynomial followed by division by $p^{(k-1)n}$ would give the same property at level one. The correction is independent of the ring. This proves the single-graph assertion in Corollary~\ref{intro:nonporc} with the stronger rational-function conclusion.

\subsection{Independent variations at fixed index}

For functions on the primes identify functions agreeing away from a finite set. They form a vector space over $\Q(t)$ by evaluating the scalar rational functions at $p$. Every nonzero denominator vanishes at only finitely many primes. Let $\mathcal R$ be the subspace of functions expressible on residue classes by rational functions over $\Q$. Closure under addition follows by taking a common multiple of the moduli.

\begin{thm}\label{independence}
Fix $e,k,r\ge1$, a graph class as in Theorem~\ref{intro:characters}, and an index $i\ge i_0$. For each prime $p$ choose any finite chain ring $R(p)$ of length $k$ and residue cardinality $p^e$. The span of the functions
\[
 p\longmapsto c_i(\G,R(p))
\]
for graphs in the class of connectivity at least $r$ has infinite-dimensional image modulo $\mathcal R$. At the threshold, a single infinite sequence of graphs can be chosen whose functions are linearly independent modulo $\mathcal R$ for every $k$ and all such choices of rings, with $e$ fixed.
\end{thm}

\begin{proof}
Choose an odd prime $l$ not dividing $e$, and distinct rational primes $a_1,a_2,\ldots$ different from $l$. Consider the functions
\[
 g_j(p)=\#\{u\in\F_{p^e}:u^l=a_j\}.
\]
We show their images are linearly independent. Fix a finite initial segment of size $h$, and form
\[
 B=\Q(\zeta_l),\qquad
 F=B(a_1^{1/l},\ldots,a_h^{1/l}).
\]
Then $\Gal(F/B)\cong(\Z/l\Z)^h$, acting by independent multiplication of the chosen radicals by $l$-th roots of unity.

For a direct justification, $B$ is unramified at each $a_j$, and the relative splitting fields of $X^l-a_i$ for $i\ne j$ are unramified above $a_j$ since their discriminants are units there. This follows also by adjoining the roots as finite \'etale algebras over the corresponding local integer ring. Their compositum remains unramified. At a prime above $a_j$ in the field generated by the previous radicals the normalized valuation of $a_j$ is therefore one. Eisenstein's criterion gives degree $l$ for the next adjunction. Since $\zeta_l$ is present, the extension is Galois over $B$ and the independent-coordinate description follows by counting the degree. These uses of cyclotomic ramification and discriminants are standard, see \cite{Neu}.

Over $\Q$ the field $F$ is a splitting field. Conjugating the subgroup $\Gal(F/B)$ by a lift of $\zeta_l\mapsto\zeta_l^u$ acts on its coordinates by the scalar $u$. Indeed any factors introduced in the choice of the lifted images of the radicals cancel under conjugation. Take $u\ne1$. Then $u-1$ is invertible modulo $l$, so the commutator subgroup of $\Gal(F/\Q)$ contains the whole of $\Gal(F/B)$. Every coordinate translation is consequently trivial on $F\cap\Q(\zeta_M)$ for every $M$.

Suppose $\sum_{j=1}^h R_j(p)g_j(p)$ belongs to $\mathcal R$, with $R_j\in\Q(t)$. On the class of one modulo a suitable $M$ its value is eventually a single rational function $R(p)$. Apply Chebotarev to the compositum with $\Q(\zeta_M)$, first prescribing identity on both fields. Then $g_j(p)=l$ for all $j$ on infinitely many primes in this class, and hence
\[
 R(t)=l\sum_{j=1}^h R_j(t)
\]
as rational functions. Next prescribe a nonzero translation in coordinate $j$ only, still acting trivially on the cyclotomic field. Conjugates of this automorphism are nonzero in that same coordinate and zero elsewhere. Its $e$-th power retains that property since $l\nmid e$. It therefore fixes no root of $X^l-a_j$ and all roots of the other polynomials. On the resulting infinitely many primes the same argument gives the previous rational identity with the $j$-th summand removed. Thus $R_j=0$ for every $j$.

Now apply \eqref{intro:identity} to each scheme $X^l=a_j$, with $q=p^e$. The scalar multiplier, even when it depends on the presentation of the scheme, is a nonzero member of $\Q(t)$ evaluated at $p$. The span of graph counts modulo $\mathcal R$ contains all the independent functions just constructed. At $i=i_0$, extract an independent sequence of graph counts at $k=1$. For fixed $k$ each is multiplied by a nonzero rational function $p^{e(k-1)n}$ modulo $\mathcal R$, by part 3 of the character theorem. Independence persists even when the orders $n$ of the graphs vary.
\end{proof}

\subsection{Cancellation across degrees}

A restriction on a single graph follows by using \eqref{eq:balance} and \eqref{eq:squares} together. Fix a choice of $R(p)$ as in Theorem~\ref{independence}. Write $v_i$ for the class of the corresponding character count modulo $\mathcal R$. By Theorem~\ref{intro:forest}, whose proof follows below, the two relations in this quotient are
\[
 \sum_i v_i=0,\qquad \sum_i t^{2ei}v_i=0.
\]
In particular, if one $v_i$ is nonzero then at least three are nonzero, since any two distinct columns $(1,t^{2ei})^{\trp}$ are independent over $\Q(t)$. More generally, if $a$ and $b$ are two distinct indices, then
\begin{equation}\label{balance2}
 (t^{2ea}-t^{2eb})v_a
   =\sum_{i\notin\{a,b\}}(t^{2eb}-t^{2ei})v_i.
\end{equation}
This records a constraint on the remaining degrees in every graph furnished by Corollary~\ref{intro:nonporc}.

Over the field, a graph of matching number $\nu$ has $N_i=0$ for $i>\nu$. One proof is to choose a nonsingular principal submatrix of size equal to the alternating rank. Such a submatrix exists by taking a basis among the coordinate images in the quotient by the radical. Its Pfaffian is nonzero, hence at least one pairing of the labels uses entirely allowed edges. The Pfaffian square identity is an integral polynomial identity and holds in every characteristic. Alternatively the determinant terms containing an odd cycle of length at least three cancel in opposite orientations, while an even cycle admits a matching. The latter proof requires no Pfaffian formula.

\begin{cor}\label{smallmatching}
If $\nu\le i_0+1$, every degree count for $\G$ in the specified graph class is a polynomial in the field cardinality $q$ over finite fields. Thus a non-PORC count over fields requires matching number at least four, or at least five in the bipartite class.
\end{cor}

\begin{proof}
Only indices $i_0,i_0+1$ can be unknown. Subtract all lower terms from the two polynomial totals. Solving the remaining two equations gives rational functions with common denominator $q^{2(i_0+1)}-q^{2i_0}$. It is monic, and Lemma~\ref{division} applies. Vanishing terms past the rank bound do not affect the argument.
\end{proof}

The two thresholds thus coexist with a restriction on how small the supporting graph can be. This is one reason to retain exact factors in the incidence identities.

\section{Weighted incidence matrices}\label{sec:forest}

We return to the vertex contraction $C_x$ in \eqref{eq:fibre}. Fix a finite chain ring $R$ and an input $x$. Define $\val(x_u)$ by $x_u\in\m^{\val(x_u)}\setminus\m^{\val(x_u)+1}$ for nonzero coordinates and put $\val(0)=k$. Set
\[
 b_u=k-\val(x_u)\in\{0,\ldots,k\}.
\]
Thus $b_u$ measures the length of the ideal generated by $x_u$ and large values indicate less divisible coordinates.

Write $C_x^-=C_x$ and define $C_x^+(y)_{uv}=x_u y_v+x_v y_u$. We use $h_-=h$. For $h_+$ allow each component of the rooted forest to be replaced by a connected unicyclic graph with odd cycle. Orient its cycle consistently and its other edges away from the cycle. Each selected edge still contributes the weight of its tail. The new maximum is over spanning configurations of the allowed components, with the empty edge set permitted. For either sign we write $h_\pm$ for this maximum on all nonnegative real weights.

\begin{thm}[Image length]\label{image}
For every $x$ one has
\[
 \ell_R(\im C_x^-)=h_-(b).
\]
If $2$ is a unit in $R$, then $\ell_R(\im C_x^+)=h_+(b)$ as well.
\end{thm}

There is a subtlety about proving this over a ring of finite length. A minor of valuation greater than or equal to $k$ vanishes there, but its valuation before reduction can contribute to the answer. We give a direct proof over a discrete valuation ring first, then an elimination argument proving independence of the lift for any chain ring.

\subsection{The minor calculation over a discrete valuation ring}

Let $\Ocal$ be a discrete valuation ring with uniformizer $\pi$, and $R=\Ocal/(\pi^k)$. Choose lifts of the $x_u$ of valuations $k-b_u$, including $\pi^k$ for a zero coordinate. Use the same symbols for lifts. Let $B^\pm$ be the incidence matrix with edge rows having entries $-1,1$ for the minus case, $1,1$ for the plus case, in the order $u,v$. Over the fraction field the lifted map is
\begin{equation}\label{fact}
 \op{diag}(x_u x_v)_{uv\in E}\ B^\pm\
       \op{diag}(x_u^{-1})_{u\in V}.
\end{equation}

Consider a square minor with selected edges and selected vertex columns. Its incidence determinant is zero unless each component of the selected graph has as many selected columns as edges. Indeed a nonzero term would have to match each edge to one of its endpoints, with all selected columns used once. In a connected component with $v$ vertices there are at least $v-1$ edges and at most $v$ selected columns. The following list is therefore exhaustive.
\begin{enumerate}
\item A tree omits one column, called its root. Repeatedly remove a nonroot leaf, expanding in its column. The determinant is $\pm1$, including the empty determinant for an isolated vertex.
\item A unicyclic component uses all its columns. Removing attached trees by leaf expansion leaves the cycle. After row sign changes in the oriented case all edges can be taken in cyclic direction. The two cycle terms then cancel. For unsigned incidence the two terms have the same sign exactly for odd cycle length, giving $\pm2$ in that case and zero otherwise.
\end{enumerate}
Thus the nonzero incidence determinants for the allowed configurations are units under the stated sign hypotheses. This is the elementary simple-graph form of the minor description in \cite{Joins}.

Orient the selected components as in the maximum. Every selected column occurs exactly once as a head. Its inverse coordinate in \eqref{fact} cancels the corresponding factor in the product of edge weights. The remaining valuation is
\[
 \sum_{u\to v}(k-b_u).
\]
Conversely any allowed configuration specifies such a minor by selecting its edges and all columns except the tree roots. In particular an oriented odd cycle in the plus case has the same weight in either cyclic direction.

Let $\delta_j$ be the minimum valuation of a nonzero $j$-minor over $\Ocal$ and $\delta_0=0$. If the nonzero Smith entries have valuations $a_1\le\cdots\le a_\rho$, then
\[
 \delta_j=\sum_{t=1}^j a_t\qquad(1\le j\le\rho).
\]
Indeed the ideal generated by the $j$-minors is unchanged by invertible row and column operations, by the Cauchy--Binet identity applied in both directions. On a diagonal matrix the ideal is generated by the product of the first $j$ entries. After reduction, the image length is
\begin{equation}\label{smith}
 \sum_{t=1}^\rho\max(0,k-a_t)
 =\max_{0\le j\le\rho}(kj-\delta_j)
 =h_\pm(b).
\end{equation}
This proves Theorem~\ref{image} for quotients of discrete valuation rings, including every ring needed in \eqref{loc} and \eqref{glob}.

\subsection{An elimination argument without a ring lift}

The following argument avoids any structural representation theorem for finite chain rings. It also gives a way to keep the whole list of Smith lengths if desired.

First reduce to coordinates $\pi^{k-b_u}$. Write $x_u=\epsilon_u\pi^{k-b_u}$ with $\epsilon_u$ a unit, taking $\epsilon_u=1$ at zero. Multiplying a row $uv$ by $\epsilon_u\epsilon_v$ and a column $u$ by $\epsilon_u^{-1}$ takes the map for the pure powers to the original map. Thus all image lengths are unchanged.

For a sign as in Theorem~\ref{image}, let $D$ be $\Z$ in the alternating case and $\Z[1/2]$ in the unsigned case. There is a ring homomorphism $D\to R$. For every minor of $B^\pm$, the preceding component argument over the integers proves that its determinant belongs to $\{0\}\cup D^\times$. We use this property in a slightly more general statement.

\begin{lem}[Weighted elimination]\label{elim}
Let $B$ be a rectangular matrix over $D$ all of whose square minors are zero or units. Give row $i$ an integer $u_i$ and column $j$ an integer $v_j$, with $u_i-v_j\ge0$ whenever $B_{ij}\ne0$. Interpret the weighted matrix in $R$ as
\[
 M_{ij}=B_{ij}\pi^{u_i-v_j}\quad\text{when }B_{ij}\ne0
\]
and as zero elsewhere. Its image length is independent of the chosen chain ring of length $k$ admitting $D\to R$. In particular it is the same as over $\F_q[t]/(t^k)$ with the same residue field.
\end{lem}

\begin{proof}
We record an elimination that is valid simultaneously for all the rings. If $B=0$ there is nothing to do. Otherwise choose a nonzero position of minimum exponent $a=u_i-v_j$ in $B$. If $a\ge k$ the entire matrix is zero in $R$. If $a<k$, move the pivot to the first position by permutations of the rows and columns along with their weights. Its coefficient $B_{11}$ is a unit, and its exponent is $a$.

Whenever $B_{i1}\ne0$, subtract
\[
 B_{i1} B_{11}^{-1}\pi^{u_i-u_1}
\]
times the first row from row $i>1$. The exponent is nonnegative by minimality. Similarly clear the first row by column operations with exponents $v_1-v_j\ge0$ whenever required. The remaining coefficient matrix over $D$ is the Schur complement
\[
 B'_{ij}=B_{ij}-B_{i1}B_{11}^{-1}B_{1j},\qquad i,j>1.
\]
If the second term is present, its exponent in the weighted operation is $(u_i-u_1)+(u_1-v_j)=u_i-v_j\ge a$. If only the first term is present that same bound holds from the pivot choice. Thus every nonzero entry of $B'$ has an allowed exponent. The operations give the weighted $B'$ in $R$, even if some of the indicated powers already vanish.

For row and column sets of the same size in $B'$, the corresponding minor is the minor of $B$ enlarged by the pivot row and column, divided by $B_{11}$. This follows by the same row clearing over $D$ without powers of $\pi$. All minor determinants for $B'$ are hence zero or units. The pivot contributes length $k-a$ and the argument continues on $B'$ with its inherited weights. The recurrence depends only on the original data and $k$. In particular it never needs to distinguish two lifts of an entry which is zero in $R$.
\end{proof}

For $B^\pm$ take $u_{ij}=(k-b_i)+(k-b_j)$ and $v_i=k-b_i$. The resulting weighted matrix on supported positions is exactly $C_x^\pm$ for pure power coordinates. Lemma~\ref{elim} reduces the length to that over a truncated power series ring, where \eqref{smith} applies. This completes the proof of Theorem~\ref{image}.

\subsection{Class counts at each level}

There is one choice of $x_u$ if $b_u=0$, and $(q-1)q^{b_u-1}$ choices otherwise. Multiply over the vertices and use \eqref{eq:fibre} and Theorem~\ref{image}. Each vector of weights contributes
\[
 (q-1)^{s(b)} q^{|b|-s(b)}q^{km-h(b)}
\]
classes, all of size $q^{h(b)}$. This proves \eqref{main:P}. The exponent $|b|-s(b)$ is nonnegative. Also $h(b)\le km$, since there are at most $m$ edges and each contributes at most $k$. Expansion of the powers of $X$ in $X=1+(X-1)$ proves positivity of the coefficients in $\N[X-1,Y]$.

A stronger factorwise statement follows. For every $j$, the coefficient of $Y^j$ is divisible by $X^{km-j}$ for $0\le j\le km$ and the quotient still belongs to $\N[X-1]$. This quotient counts vertex vectors with a given image length. In particular it sums over $j$ to $X^{kn}$. Equivalently,
\[
 P_{\G,k}(X,X)=X^{k(n+m)},
\]
as expected by summing the sizes of all classes.

\subsection{Recovering level one and interpreting level two}

For $S\subseteq V$ write $\G[S]$ for the induced graph, $\kappa(S)$ for its number of components, with $\kappa(\varnothing)=0$, and $N[S]$ for the closed neighbourhood. At level one one has
\begin{equation}\label{one}
 h(\mathbf 1_S)=|N[S]|-\kappa(S).
\end{equation}
Indeed the edges with paid tail inside $S$ and head also in $S$ form a forest there, contributing at most $|S|-\kappa(S)$. Every outside neighbour contributes at most one more as a head. To achieve this value take a rooted spanning tree of each component on $S$ and attach each outside neighbour as a leaf to one chosen neighbour in $S$. All other vertices may be isolated. Inserting this expression into \eqref{main:P} recovers the level-one formula of \cite[Theorem A]{Ross}.

At level two use $U\subseteq S\subseteq V$ to record the coordinates of weights two and at least one respectively. The formula specializes to
\[
 \sum_{U\subseteq S\subseteq V}
 (X-1)^{|S|} X^{|U|+2m-h(\mathbf1_S+\mathbf1_U)}
 Y^{h(\mathbf1_S+\mathbf1_U)}.
\]
The two one-level forests cannot in general be optimized independently. For example, on the path $a-b-c$ take $S=\{a,b,c\}$ and $U=\{a,c\}$. The maximum on $S$ is two and on $U$ it is one. The orientation from $a$ through $b$ to $c$ attains both in this example. For a strict loss, take the path $a-b-c-d$ with $S$ all four vertices and $U=\{a,d\}$. On $S$ the maximum is three and on $U$ it is two. An orientation of a spanning tree away from one root cannot have both endpoint leaves as tails. The combined maximum is four, by rooting at $a$ or by taking the two disjoint end edges. The sum of the separate maxima would have been five.

\section{Finite rational formulas}\label{sec:cones}

We include the average kernel functions because the alternating one recovers the class-counting series, and a small change in the allowed components gives the symmetric one. These functions are studied in \cite{ASK,ASKdual,RV,Joins}. We specify our normalization since the shift by $m$ matters for all the pole positions.

\subsection{Expected kernel size}

Choose independent uniform entries on the edges of $\G$ over $R$, forming an alternating matrix or a symmetric matrix with diagonal zero. Let $A_k^\pm(q)$ denote the average size of its kernel, with the minus sign for the alternating case and with $2$ a unit for the plus case. The edge-label map to the value of the matrix at $x$ is the transpose of $C_x^\pm$ up to signs. Its image has cardinality $q^{h_\pm(b)}$. Hence the probability of killing $x$ is its reciprocal. Summing over $x$ gives
\begin{equation}\label{ask}
 A_k^\pm(q)=
 \sum_{b\in\{0,\dots,k\}^V}(1-q^{-1})^{s(b)}
             q^{|b|-h_\pm(b)}.
\end{equation}
In particular $K_k(q)=q^{km}A^-_k(q)$. Put $A_0^\pm=1$ and let $W^\pm_\G(X,T)$ be the series with coefficients $A_k^\pm(X)$ from the right side. Thus
\[
 Z_{\G,q}(s)=W^-_\G(q,q^{m-s}).
\]
This is the normalization of the adjacency average of \cite[Theorem A]{RV}. We reserve $T$ for the series variable before specialization.

\subsection{A subdivision of the cube}

For either sign let $h_*$ denote the corresponding maximum. Each allowed oriented configuration gives a linear form with nonnegative integral coefficients on $\R^V$. Keep one copy of each distinct linear form. Subdivide the closed unit cube by the hyperplanes where any two of these forms agree. This means taking all the closed cells in the hyperplane arrangement restricted to the cube and all their faces. Denote the resulting collection of nonempty faces by $\mathcal F$, including maximal cells. On each face one fixed form computes $h_*$ everywhere. Indeed the comparisons have fixed weak signs there, so a form maximal at a relative interior point remains maximal throughout the face.

Every face $D$ is a rational polytope. Let $c_D$ be the average of its vertices. This is an interior point relative to its affine span, since every proper face omits at least one of the vertices. Write
\[
 r_D=(k_D,b_D)
\]
for the primitive integral vector on the ray through $(1,c_D)$. Equivalently $k_D$ is the least positive integer for which $k_Dc_D$ is integral and $b_D=k_Dc_D$.

For a strictly increasing nonempty chain of faces $\mathcal D=(D_1,\ldots,D_j)$ define
\begin{align*}
 s_{\mathcal D}&=s(c_{D_j}),\\
 B_{\mathcal D}
 &=\Bigl\{\sum_{a=1}^j\lambda_a r_{D_a}:0<\lambda_a\le1\Bigr\}
 \cap\Z^{1+n}.
\end{align*}
For a lattice vector $(k,b)$ in the cone on the cube use the monomial
\[
 M(k,b)=T^k X^{|b|-h_*(b)}.
\]
The half-open interval in the definition of $B_{\mathcal D}$ contains one and excludes zero. This convention corresponds to open cones.

\begin{thm}[Face-chain formula]\label{chain}
With the indicated choice of sign,
\begin{equation}\label{eq:chain}
 W^\pm_\G(X,T)=1+
 \sum_{\mathcal D}(1-X^{-1})^{s_{\mathcal D}}
 \frac{\sum_{u\in B_{\mathcal D}}M(u)}
 {\prod_{D\in\mathcal D}(1-M(r_D))}.
\end{equation}
For the full class-size series $\sum_{k\ge0}P_{\G,k}(X,Y)T^k$ take the minus sign and replace the monomial throughout by
\[
 M_{\rm cl}(k,b)=T^kX^{km+|b|-h(b)}Y^{h(b)}.
\]
\end{thm}

\begin{proof}
The simplices whose vertices are the $c_D$ along chains subdivide the cube. To see this, start with the vertices and proceed by increasing face dimension. The boundary of a positive-dimensional face has already been subdivided compatibly along all its faces. Coning its simplices to $c_D$ gives the required subdivision of $D$. Every line from the interior point toward a distinct point in $D$ has a unique last point on the boundary. This proves the covering and intersection properties, and the new simplices are nondegenerate because the centre is outside the supporting affine hyperplanes of proper faces.

The relative interiors of the simplices therefore partition the cube. By taking the corresponding cones in one more dimension, every lattice point $(k,b)$ with $k>0$ and $0\le b_v\le k$ occurs in exactly one relative interior. The ray generators for that cone are linearly independent. The support of $b$ is the support of the centre of its largest face. In fact a coordinate zero at this centre is zero at all vertices of the face by nonnegativity and hence throughout the face. A positive coordinate at the centre contributes positively because every ray coefficient is strictly positive.

On this cone $h_*$ agrees with a single linear form. Therefore monomials multiply upon addition. Write each strictly positive ray coefficient uniquely as a nonnegative integer plus a real number in $(0,1]$. Subtracting the integer combination of integral rays leaves a lattice point of $B_{\mathcal D}$. Conversely the sum of such a point with an arbitrary nonnegative integral combination of the rays belongs to this relative interior. Linear independence gives uniqueness. Summing the geometric series gives \eqref{eq:chain}, with the origin contributing one. The same reasoning applies to $M_{\rm cl}$ because both exponents are linear on the cone.
\end{proof}

This is the elementary fundamental-parallelepiped method for rational cones, cf.\ \cite{BeckDev,Brion}. The only combinatorial inputs here are the labelled graph, its allowed spanning configurations and the face lattice obtained by comparing their linear forms. Every sum in the displayed rational expression is finite. In particular it also specifies all class-size coefficients at once, completing Theorem~\ref{intro:forest}. No efficiency bound on this subdivision is implied.

\begin{ex}[A single edge]\label{edgeex}
For two vertices joined by one edge, $h(b)=\max(b_1,b_2)$. At level $k$ there is one vertex pair of maximum zero, and for $1\le j\le k$ there are $q^{2j}-q^{2j-2}$ with maximum $j$. Consequently
\begin{align*}
 P_{\G,k}(q,Y)&=q^k+(1-q^{-2})q^k\sum_{j=1}^k q^j Y^j,\\
 \sum_{k\ge0}P_{\G,k}(q,Y)T^k
 &=\frac{1-YT}{(1-qT)(1-q^2YT)}.
\end{align*}
For instance the character calculation at this same level has $q^{2k}$ linear characters and $(q-1)q^{i-1}q^{2k-2i}$ of degree $q^i$ for $1\le i\le k$, one contribution for each edge label of length $i$. Summing these characters gives precisely $P_{\G,k}(q,1)$.
\end{ex}

\section{Spanning trees and optimal weights}\label{sec:trees}

We now work only with the alternating sign and the class counts. The expression $f(b)=|b|-h(b)$ is concave and homogeneous of degree one. These properties follow because $h$ is the maximum of finitely many linear forms. The continuous and integral optimizations in Theorem~\ref{intro:leading} will be useful in different ways. A spanning tree interpretation gives feasible certificates for both.

\subsection{One extra vertex}

Adjoin a vertex $*$ adjacent to every vertex of $\G$. Denote the resulting graph by $\G^*$ and set $b_*=0$. Give each edge $uv$ weight $b_u+b_v$. Every spanning tree $T$ of $\G^*$ yields a rooted forest of $\G$ by removing $*$ and designating its former neighbours as roots. Each component has exactly one such neighbour by connectivity and acyclicity. Conversely attach the root of each tree of a rooted forest to $*$.

Orient $T$ away from $*$. The original vertices each occur once as a head. The total weight of the heads is therefore $|b|$, and the tails contribute exactly the forest weight. It follows that
\begin{equation}\label{tree}
 f(b)=2|b|-\max_T\sum_{u\in V}\deg_T(u)b_u
     =\min_T\sum_{u\in V}(2-\deg_T(u))b_u.
\end{equation}
Here $T$ ranges over all spanning trees of $\G^*$. Thus evaluation at a given $b$ uses just a maximum-weight spanning tree. The geometry of the whole maximizing set involves the changes of tree as $b$ varies.

We will use a simple criterion for maximality at a fixed weighting. For each threshold $\tau$ consider the subgraph with edges of weight at least $\tau$. A spanning tree which contains a maximal forest in every such subgraph has maximum weight. Indeed, at each threshold no tree can have more edges above the threshold than a maximal forest there, and all such maximal forests have the same size. Writing the weight as a sum of successive differences times these edge counts proves the assertion. Processing edges in decreasing order, taking each edge that joins two previously distinct components, constructs such a tree. This is the maximum-weight form of Kruskal's algorithm \cite{Kruskal}.

\subsection{A certificate and its converse}

Let $\mu$ be a probability distribution on the finite set of spanning trees of $\G^*$. Write
\[
 d_u(\mu)=2-\E_\mu\deg_T(u),\qquad
 B(\mu)=\sum_{u\in V}\max(0,d_u(\mu)).
\]
We call $d_u$ the expected degree deficit. We first use this name for the old vertices of the enlarged graph, and later for vertices of subgraphs before attaching their connecting edges.

\begin{prop}\label{dual}
One has
\[
 L=\min_\mu B(\mu).
\]
A weighting $w$ and a distribution $\mu$ are simultaneously optimal if and only if
\begin{enumerate}
\item all positive-probability trees maximize the tree weight at $w$, and
\item $w_u=1$ whenever $d_u(\mu)>0$, and $w_u=0$ whenever $d_u(\mu)<0$.
\end{enumerate}
In particular, once a distribution certifies one optimum, every other optimum must satisfy these same two tests for that distribution.
\end{prop}

\begin{proof}
For every $b$ in the unit cube, \eqref{tree} gives
\begin{equation}\label{dualineq}
 f(b)\le\sum_{u\in V}d_u(\mu)b_u\le B(\mu).
\end{equation}
Equality in the first inequality means exactly that all supported trees optimize the same linear expression. Equality in the second gives the coordinate conditions. To see that both can be attained jointly, view the first expression in \eqref{tree} in its minimum form as a finite game. One player chooses a cube vertex, the other a spanning tree, and the payoff is $\sum_{u}(2-\deg_T(u))b_u$. The means of distributions on cube vertices fill the cube. The finite minimax theorem \cite{vN} gives equality of the two optimum values. Compactness gives attainment. The final assertion follows by substituting any optimal pair into \eqref{dualineq}.
\end{proof}

All certificates used below can also be checked directly by \eqref{dualineq}, without using the minimax theorem. If all deficits are nonnegative, then their sum has a simple meaning. The enlarged tree has $n$ edges, so
\begin{equation}\label{stardeg}
 \sum_{u\in V}d_u(\mu)=\E_\mu\deg_T(*).
\end{equation}
In the forest description the right side is the expected number of components.

\subsection{Some first bounds}

The following inequalities are helpful when searching for fractional examples. For a graph on at least one vertex,
\[
 1\le D_1\le L\le \alpha(\G),
\]
where $\alpha(\G)$ in this display denotes the maximum size of an independent vertex set. Indeed $f(\mathbf1_V)$ is the number of connected components, by \eqref{one}. For the upper bound we give a direct argument. Order the vertices by decreasing weight and form a maximal independent set $I$ greedily. Each skipped vertex $v$ has a chosen neighbour of weight at least $b_v$. Attach it as a leaf to one such neighbour. This gives a rooted forest with weight at least $\sum_{v\notin I}b_v$. Hence $f(b)\le\sum_{v\in I}b_v\le|I|$ on the unit cube.

An independent formula for the first level follows from \eqref{one},
\[
 D_1=\max_{S\subseteq V}\big(\kappa(S)-|N[S]\setminus S|\big).
\]
The maximum can also be written
\begin{equation}\label{tough}
 D_1=\max_{U\subseteq V}
          \bigl(\kappa(V\setminus U)-|U|\bigr).
\end{equation}
One inequality follows by taking $U=V\setminus S$, since $N[S]\setminus S\subseteq U$. For the other, take $U=N[S]\setminus S$. Deleting $U$ leaves the components of $S$ intact and can only add components. This recovers a familiar vertex-separation quantity, while the extension to all real weights can take strictly larger values.

If $\G$ has a Hamiltonian path, a tree of $\G^*$ consisting of that path and one edge from an endpoint to $*$ gives $L\le1$ by \eqref{dualineq}. Thus $L=D_1=1$ in that case. A spanning disjoint union of $t$ paths, with singletons permitted, similarly gives $L\le t$. These bounds use expected deficits of deterministic trees. Fractional certificates will come from distributions with support on several trees.

\section{The leading local pole}\label{sec:local}

At a fixed level the class number polynomial from \eqref{main:P} has degree $km+D_k$ and leading coefficient $a_k$. Indeed each term has degree $km+f(b)$ and leading coefficient one. Consequently no leading coefficient cancellation is possible even before expanding in $X-1$. For every prime power $q$,
\begin{equation}\label{Kbounds}
 2^{-n}q^{km+D_k}\le K_k(q)\le(k+1)^n q^{km+D_k}.
\end{equation}
This follows by expressing each summand as
$(1-q^{-1})^{s(b)}q^{km+f(b)}$, keeping one maximizing summand for the lower bound and using all $(k+1)^n$ summands for the upper bound.

\subsection{Location and order}

The maximum $L$ is rational. For example the subdivision in Section~\ref{sec:cones} is rational and $f$ is linear on each of its cells. A vertex of one of them attains the maximum. Moreover
\[
 D_k\le kL,\qquad D_{j\ell}=j\ell L\quad(j=1,2,\ldots)
\]
whenever $\ell\mathcal P$ has an integral point, by scaling. Estimate \eqref{Kbounds} gives absolute convergence of $Z_{\G,q}$ for $\Re s>m+L$ and divergence at $s=m+L$. As the real variable decreases to this boundary the sum tends to infinity by monotonicity. Rationality in $q^{-s}$ from Theorem~\ref{chain} therefore forces a genuine pole.

We identify its exact order. Formula~\eqref{tree} gives
\[
 \mathcal P=[0,1]^V\cap
 \bigcap_T\Bigl\{b:\sum_{u\in V}(2-\deg_T(u))b_u\ge L\Bigr\}.
\]
This is a polytope. It is a union of faces of our subdivision, since on each cell $f$ is affine and either misses its global maximum or attains it along a face. Write $t=\dim\mathcal P$. A face $D$ belongs entirely to $\mathcal P$ if and only if $c_D$ does. Indeed an affine function attaining its maximum at a relative interior point is constant on the face.

Use the rational series for class numbers at $X=q$, $Y=1$, $T=q^{-s}$. Its denominator factor for $D$ becomes
\[
 1-q^{-k_D(s-m-f(c_D))}.
\]
It vanishes at $s=m+L$ precisely for $D\subseteq\mathcal P$. Each vanishing factor has a simple zero with positive real derivative there. A strict chain contains at most $1+t$ such faces. That many occur in a complete flag of a $t$-dimensional face in $\mathcal P$, since the finite union of lower-dimensional faces cannot fill a polytope of dimension $t$.

Every numerator at the real point is strictly positive. The sum of the primitive ray generators is a lattice point of $B_{\mathcal D}$, and $(1-q^{-1})^{s_{\mathcal D}}>0$. The nonvanishing denominator factors there are positive too. Therefore the leading coefficients of the most singular terms have the same positive sign. We obtain exactly order $1+t$, proving the local part of Theorem~\ref{intro:leading}.

\subsection{The normalized coefficients}

The argument also describes the size of $K_k(q)$ on each progression of levels. We state this refinement because it distinguishes a large denominator of a pole from a large order of a pole.

\begin{prop}\label{osc}
For fixed $q$ there are an integer $B\ge1$, real polynomials $Q_0,\ldots,Q_{B-1}$ of degree exactly $t$ with positive leading coefficients, and $\eta>0$ such that
\[
 q^{-k(m+L)}K_k(q)=Q_{k\bmod B}(k)+O(q^{-\eta k}).
\]
One may take $B$ to be the least common multiple of the $k_D$ for $D\subseteq\mathcal P$ in the face-chain formula.
\end{prop}

\begin{proof}
In the series variable $u=Tq^{m+L}$ the factors are $1-u^{k_D}q^{k_D(f(c_D)-L)}$. Poles on the unit circle are roots of unity of order dividing $B$, with order at most $1+t$ by the same chain argument. Every other pole is strictly outside the unit circle. Partial fractions give polynomial coefficients of degree at most $t$ multiplied by roots of unity to the power $k$, plus terms decaying exponentially. The latter follow since there are finitely many poles, and powers of $k$ can be absorbed by reducing $\eta$. Grouping by residue class gives polynomials real on that progression, hence with real coefficients.

To see positivity in every progression, choose affinely independent rational points $w_0,\ldots,w_t$ of $\mathcal P$ and a common denominator $a$. For $j=\floor{k/a}$, all vectors
\[
 b=a\sum_{\nu=0}^t u_\nu w_\nu,\qquad
 u_\nu\in\N,\quad\sum_\nu u_\nu=j
\]
are distinct lattice points in $[0,k]^V$. They have $f(b)=ajL$ by convexity of $\mathcal P$ and homogeneity, also for $j=0$. There are $\binom{j+t}{t}$ such points. Each contributes at least $2^{-n}q^{-aL}$ after the displayed normalization. This forces degree $t$ and positive leading coefficient on every progression.
\end{proof}

\section{The global Euler product}\label{sec:global}

The extraction of polar factors from counting series has a broader context in the analytic theory of zeta functions of groups \cite{duG}. For the bivariate representation and class-counting functions see \cite{Lins,Lins2}. Here the uniform forest formula gives direct access to the leading terms at each fixed level. We use it to extract the exact order in the one-variable specialization.

By the Chinese remainder theorem, the group of \eqref{law} over a finite product of rings is the direct product of the groups over the individual rings. Class numbers multiply. The local ring at a nonzero prime ideal $\p$ of $\Ocal_K$, reduced modulo $\p^k$, is a chain ring of length $k$ with residue size $q=\mathrm N\p$. Thus for sufficiently large $\Re s$,
\begin{equation}\label{product}
 Z_{\G,K}^{\rm glob}(s)=\prod_\p Z_{\G,\mathrm N\p}(s).
\end{equation}
For instance $K_k(q)\le q^{k(n+m)}$ gives absolute convergence for $\Re s>n+m+1$ using the Dedekind zeta series. The product identity continues wherever both sides converge absolutely. For estimates involving a divergent boundary it suffices to take finite products with nonnegative terms at real $s$.

\subsection{Only finitely many levels determine the abscissa}

Choose a positive integer $\ell$ as in Theorem~\ref{intro:leading}. Since $D_\ell=\ell L$, the number $A$ defined there satisfies $A\ge L+1/\ell$. On the other hand
\[
 \frac{D_k+1}{k}\le L+\frac1k
\]
for every $k\ge1$. Therefore the maximum over all positive integers is attained within $\{1,\ldots,\ell\}$, and no larger level can tie. This proves the asserted finiteness of $J$. In particular $A>L$. This positive gap will also justify continuation through the boundary.

For $\sigma=m+A+\ep$ with $\ep>0$, estimate \eqref{Kbounds} yields
\begin{align*}
 \sum_{k\ge1}K_k(q)q^{-k\sigma}
 &\le\sum_{k\ge1}(k+1)^n q^{-1-k\ep}\\
 &\le q^{-1-\ep}\sum_{k\ge1}(k+1)^n 2^{-(k-1)\ep}.
\end{align*}
The last constant is finite and the prime ideal sum of $q^{-1-\ep}$ converges. This proves absolute convergence. At $s=m+A$ fix any $k\in J$. The terms of \eqref{glob} for the ideals $\p^k$ alone are at least $2^{-n}(\mathrm N\p)^{-1}$ each. Their sum diverges. Indeed the logarithm of the Euler product of $\zeta_K(s)$ tends to infinity as $s\downarrow1$ by its simple pole, whereas the contribution from powers at least two is bounded by convergence at two \cite{Dedekind}. Hence the abscissa is $m+A$.

\subsection{Extraction of the leading polar factors}

Put $\beta=m+A$ and $\theta=A-L>0$. For fixed $k$ we have
\[
 K_k(q)=q^{km+D_k}\bigl(a_k+O_k(q^{-1})\bigr)
\]
with constants also depending on the graph. For $k\in J$ put $u_{\p,k}=q^{D_k-k(s-m)}$. We prove that for some $\delta>0$ there is a factorization
\begin{equation}\label{factorzeta}
 Z_{\G,K}^{\rm glob}(s)=
 H(s)\prod_{k\in J}\zeta_K\bigl(k(s-m)-D_k\bigr)^{a_k}
\end{equation}
with $H$ holomorphic in $\Re s>\beta-\delta$ and $H(\beta)>0$.

Take an integer $R_0>\max J$ such that $R_0\theta/2>2$. For $\Re s>\beta-\theta/2$ the contribution in one local series from levels $k\ge R_0$ is bounded in modulus by
\[
 \sum_{k\ge R_0}(k+1)^nq^{-k\theta/2}
 \ll_{\G,R_0,\theta}q^{-R_0\theta/2}.
\]
This uses $D_k\le kL$. Among the remaining finitely many positive levels, for $k\notin J$ we have $kA-D_k>1$. We can choose $0<\delta<\theta/2$ so small that throughout $\Re s>\beta-\delta$ the total at those levels is $O(q^{-1-\ep})$ for some $\ep>0$, and $|u_{\p,k}|\le q^{-3/4}$ for all $k\in J$.

In this half-plane define
\[
 H_\p(s)=Z_{\G,q}(s)\prod_{k\in J}(1-u_{\p,k})^{a_k}.
\]
The first-order terms $\sum_{k\in J}a_k u_{\p,k}$ cancel. All products of at least two such monomials are $O(q^{-3/2})$. The errors from replacing the coefficients by their leading terms are $O(q^{-7/4})$ at these levels. Consequently
\[
 H_\p(s)=1+O(q^{-1-\ep'})
\]
for some $\ep'>0$, uniformly in the prime ideal and in the half-plane. The local factors are holomorphic there by the local abscissa, and their product converges locally uniformly to $H$. At $\beta$ each factor is positive, and summability of the errors implies that the product is nonzero there. Equation~\eqref{factorzeta} follows first by absolute convergence, then by meromorphic continuation.

Each zeta argument in \eqref{factorzeta} takes the value one at $\beta$, with derivative $k$. The simple pole of the Dedekind zeta function gives the remaining assertion of Theorem~\ref{intro:leading}. In particular the order of the global pole depends on the number of maximizing \emph{integer vectors}, which need not be the dimension of the continuous maximizing face plus one.

\subsection{A summatory formula}

Let $b_0=\sum_{k\in J}a_k$ and $\rho_K=\op{Res}_{s=1}\zeta_K(s)$. For an ideal $\mathfrak a$ denote its coefficient in \eqref{glob} by $C(\mathfrak a)$. The preceding estimates yield
\begin{equation}\label{sum}
 \sum_{\mathrm N\mathfrak a\le x} C(\mathfrak a)
 \ \sim\
 \frac{H(\beta)}{\beta(b_0-1)!}
 \prod_{k\in J}\left(\frac{\rho_K}{k}\right)^{a_k}
 x^\beta(\log x)^{b_0-1}.
\end{equation}
Indeed, group by positive integer norms to obtain an ordinary Dirichlet series with nonnegative coefficients. The continuation just proved has no singularity on $\Re s=\beta$ except the pole at $\beta$, since the Dedekind zeta function has no other pole on the line through one. The leading Laurent coefficient is $H(\beta)\prod_{k\in J}(\rho_K/k)^{a_k}$. The pole form of the Ikehara--Delange theorem \cite{Delange} gives \eqref{sum}. The nonempty graph cases have $\beta>0$, and even for the empty graph the trivial Euler factors give $\beta=1$.

As a normalization check take the one-edge example from Section~\ref{sec:cones}. Its local unrefined series at $T=q^{-s}$ is
\[
 \frac{1-q^{-s}}{(1-q^{1-s})(1-q^{2-s})}.
\]
Thus its global series is $\zeta_K(s-1)\zeta_K(s-2)/\zeta_K(s)$, with abscissa three and simple pole there. In the maximization, $f(b)=\min(b_1,b_2)$ gives $L=1$, $J=\{1\}$ and $a_1=1$, in agreement with both pole formulas.

\section{A pole with denominator four}\label{sec:eleven}

We first give an explicit graph and a probability distribution on trees of its enlargement. It is useful to see why the fractional values below are forced. Choosing a fractional point of the cube only provides a lower bound on an optimum. The distribution gives the reverse inequality, and its support will also determine the maximizing point.

\subsection{The graph and a feasible vector}

Take a triangle $x_1,x_2,x_3$. From each $x_i$ draw a path $x_i,u_i,z$ of length two to a common vertex $z$, with distinct intermediate vertices. Add a triangle $z,a,b$ and two pendant edges $aA,bB$. Denote this graph by $\G$. It has eleven vertices and fourteen edges. Use the weight vector
\begin{equation}\label{elevenweights}
 w_{u_i}=w_A=w_B=1,\qquad
 w_{x_i}=3/4,\qquad
 w_z=w_a=w_b=1/2.
\end{equation}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \i/\x/\y in {1/0/1.7,2/0/-1.7,3/1.65/0}
    \node[dot,label=left:$x_{\i}$] (x\i) at (\x,\y) {};
 \foreach \i/\x/\y in {1/2.65/1.7,2/2.65/-1.7,3/3.10/0}
    \node[unit,label=above:$u_{\i}$] (u\i) at (\x,\y) {};
 \node[dot,label=above:$z$] (z) at (4.9,0){};
 \node[dot,label=above:$a$] (a) at (6.8,1.2){};
 \node[dot,label=below:$b$] (b) at (6.8,-1.2){};
 \node[unit,label=right:$A$] (A) at (8.65,1.2){};
 \node[unit,label=right:$B$] (B) at (8.65,-1.2){};
 \draw[edge](x1)--(x2)--(x3)--(x1);
 \foreach \i in {1,2,3}{
   \draw[support](x\i)--(u\i);
   \draw[edge](u\i)--(z);}
 \draw[aux](z)--(a)--(b)--(z);
 \draw[edge](a)--(A) (b)--(B);
\end{tikzpicture}
\caption{The eleven-vertex graph. Open circles have weight one. The three heavier edges on the left contract to three vertices which, with $z$, give a complete graph on four vertices. The dashed triangle is at the last weight threshold used in the enlarged graph.}
\label{fig:eleven}
\end{figure}

Give the new vertex $*$ of $\G^*$ weight zero. The three edges $x_i u_i$ have weight $7/4$. At weight $3/2$ we have the two pendant edges and, after contracting the heavier edges, all six edges of a complete graph on the three contracted vertices and $z$. Thus a maximum tree takes all three heavy edges, both pendants and three edges giving a spanning tree on the four contracted vertices. The weight-one edges can finish the connection to $*$ with three more edges. The maximum tree weight is
\[
 3\cdot\frac74+5\cdot\frac32+3=\frac{63}{4}.
\]
All assertions about optimality here follow from the successive threshold test of Section~\ref{sec:trees}. Since $|w|=35/4$, we get
\[
 f(w)=2\cdot\frac{35}{4}-\frac{63}{4}=\frac74.
\]
The equality of the maximum tree weight with the eventual local pole in this example is incidental. The pole formula uses $m+f(w)$ once optimality has been established.

\subsection{A matching distribution}

Include all $x_i u_i,aA,bB$. Choose a uniform spanning tree of the contracted complete graph on four vertices. Each edge has inclusion probability $1/2$ by symmetry, since three of the six edges are used. At the last threshold the graph has three blocks with labels $z,a,b$. Within the triangle take
\[
 \begin{array}{c|ccc}
 \text{selection from }\{za,zb\}&za&zb&\varnothing\\
 \hline
 \text{probability}&1/4&1/4&1/2
 \end{array}
\]
and independently take $ab$ with probability $3/4$. No triangle cycle occurs. For each resulting component attach one edge from $*$ to a vertex of weight one therein. In the component of $z$ choose a uniformly random $u_i$. In a remaining component choose uniformly among $A,B$ that belong to it.

The trees all maximize weight at $w$. The expected degrees, excluding the new vertex, are as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Vertex & Computation & Expected degree\\
\midrule
$x_i$ & $1+2(1/2)$ & $2$\\
$u_i$ & $1+1/2+1/3$ & $11/6$\\
$z$   & $3(1/2)+1/2$ & $2$\\
$a,b$ & $1+1/4+3/4$ & $2$\\
$A,B$ & pendant and possible attachment & $<2$\\
\bottomrule
\end{tabular}
\end{center}
For strictness in the last row, the component in question joins that of $z$ with positive probability, and in this event neither leaf can receive its star edge. Every deficit is nonnegative and every strictly positive deficit occurs at a vertex of weight one. Proposition~\ref{dual} proves $L=7/4$. Thus the pole is $14+7/4=63/4$ over every compact discrete valuation ring. This already answers the half-integrality question negatively.

\subsection{Why the pole is simple}

Every optimizing vector $b'$ must give weight one to $u_i,A,B$. Moreover every tree in the support of the preceding distribution must be optimal for $b'$. Compare a tree using no triangle edge among $z,a,b$ with one using just $za$, with internal trees fixed. Each is in the support, and one edge to $*$ of weight one has been traded for $za$. Hence $b'_z+b'_a=1$. The other two single-edge choices similarly give
\[
 b'_z+b'_b=b'_a+b'_b=1.
\]
It follows that $b'_z=b'_a=b'_b=1/2$.

All spanning trees of the contracted complete graph on four vertices have equal total weight under $b'$, by varying just that part. Thus all six of its edges have equal weight. Indeed any two edges of a triangle can be exchanged in a spanning tree containing the other two sides of that triangle as appropriate. More explicitly, choose one side to be common and join the fourth vertex by the same edge in both trees. The two other sides then have equal weight. The triangles overlap, giving equality for all six. The edges through $z$ have weight $3/2$, and equality of the three remaining pair sums now forces every $b'_{x_i}=3/4$. Consequently the maximizing polytope is a point. By Theorem~\ref{intro:leading} the pole is simple.

\section{A construction for the global series}\label{sec:doubling}

A large denominator in the local optimization need not appear directly in the global series. The additive term one in $D_k+1$ can favour the first level even when the continuous maximum has large denominator. Combining two copies of the graph controls this competition.

\begin{lem}[Connecting copies]\label{joincopies}
Suppose $\G$ is connected and $L=2-1/D$ with $D\ge2$ an integer. Suppose a maximizing vector $w$ has $Dw$ integral. Let $z$ be a vertex such that some maximum-weight tree of $\G^*$ at $w$ has a path from $z$ to $*$ all of whose edges have weight at least $2w_z$.

Let $\Delta$ be formed from two disjoint copies of $\G$ by adding an edge between their vertices $z$. Then
\begin{align}
 L(\Delta)&=4-2/D,\label{Ldelta}\\
 D_k(\Delta)&\le 2\floor{k(2-1/D)},\qquad
 D_D(\Delta)=4D-2,\label{Ddelta}\\
 A(\Delta)&=4-1/D,\qquad J(\Delta)=\{D\}.\label{Adelta}
\end{align}
If $w$ was the unique maximizer, the leading local and global poles for $\Delta$ are both simple.
\end{lem}

\begin{proof}
On a disjoint union, $h$ and $f$ are additive, since forests can be chosen independently. Adding an edge can only increase $h$ and hence can only decrease $f$. Restricting a vector of $\Delta$ to the two copies gives the upper bound in \eqref{Ldelta} and the upper inequality of \eqref{Ddelta}. For the latter use integrality of $D_k$ in each copy before adding.

For equality put $w$ on both copies and use the two indicated trees, sharing only the new vertex $*$. They form a maximum-weight spanning tree before adding the edge. In this tree every edge on the path between the two copies of $z$ has weight at least that of the new edge. Given any competing tree containing the new edge, remove that edge. One of the edges on the old path crosses the resulting cut. Adding it yields a tree in the old graph of at least the competing weight. Thus the maximum tree weight has not increased. By \eqref{tree}, the combined vector attains $4-2/D$. Scaling by $D$ proves equality at that level.

For $1\le k<D$ the upper inequality gives
\[
 \frac{D_k(\Delta)+1}{k}\le\frac{2(2k-1)+1}{k}=4-\frac1k.
\]
For $k\ge D$ the continuous bound gives
\[
 \frac{D_k(\Delta)+1}{k}\le4-\frac2D+\frac1k .
\]
The bounds are strictly below $4-1/D$ except at $D$, where equality holds. This proves \eqref{Adelta}.

Finally, saturation of the continuous bound requires that both restrictions attain $L$ on their respective copies. If $w$ is unique, their combination is the unique maximizer for $\Delta$. The lattice vector at the critical level $D$ must then be exactly the combined maximizer scaled by $D$. The two order formulas of Theorem~\ref{intro:leading} each give one.
\end{proof}

For the graph of Figure~\ref{fig:eleven}, take its distinguished vertex $z$ and $D=4$. All selected tree edges have weight at least one, and the new edge has weight one. There are now $22$ vertices and $29$ edges. The first four bounds on $(D_k(\Delta)+1)/k$ are
\[
 3,\qquad \frac72,\qquad \frac{11}{3},\qquad \frac{15}{4}.
\]
The last is attained. The abscissa over every number field is $29+15/4=131/4$. Divergence at the boundary already comes from the fourth powers of prime ideals. The pole is simple and hence \eqref{sum} has no logarithmic factor here.

The same reasoning clarifies the competition between lattice levels on the original eleven-vertex graph. There $(D_k+1)/k\le 2$ for $1\le k\le4$ and is strictly smaller afterwards. Connectedness gives $D_1\ge1$, so the global abscissa of that graph itself is $14+2=16$. Thus the two examples serve different purposes.

\section{Connected graphs with dyadic denominators}\label{sec:dyad}

We extend the concrete certificate by a recursive construction. The underlying graph of each block is independent of the weights used to certify its optimum. A vertex of weight one will be called a unit vertex within this construction.

\subsection{Blocks and the distribution inside a block}

For $0<c<1$ each block $B_d(c)$ has a distinguished vertex of weight $c$, its anchor.
\begin{itemize}
\item $B_0(c)$ consists of the anchor and one unit vertex joined by an edge.
\item For $d\ge1$ put $h_0=(1+c)/2$. Take disjoint copies of $B_{d-1}(h_0)$, $B_0(h_0)$, $B_0(h_0)$ with anchors $x_1,x_2,x_3$. Join these anchors by a triangle. Add a new anchor $z$ of weight $c$ and join it to every unit vertex of the three smaller blocks.
\end{itemize}
This is a connected simple graph. Its vertex count is $2+5d$ and its number of unit vertices is $1+2d$. The new edges all have weight $1+c=2h_0$, strictly less than any edge of the three smaller blocks. In fact the minimum internal edge weight of $B_d(c)$ is always $1+c$, by induction.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
 \foreach \x/\n in {0/1,4/2,8/3}{
   \draw[rounded corners,draw=ink!45,fill=ink!3] (\x-1.6,-.84) rectangle (\x+1.6,.62);
   \node[dot] (x\n) at (\x,-.28){};
   \node[unit] (u\n) at (\x,.28){};
   \draw[edge] (x\n)--(u\n);
   }
 \node[unit] (u4) at (-.88,.28){};
 \node[unit] (u5) at (.88,.28){};
 \node[dot,label=above:$z$] (z) at (4,2.85){};
 \foreach \i in {1,2,3,4,5}\draw[support](z)--(u\i);
 \draw[edge] (x1)--(x2)--(x3);
 \draw[edge] (x1) to[bend right=27] (x3);
 \node[left] at (x1) {$x_1$};
 \node[below] at (x2) {$x_2$};
 \node[right] at (x3) {$x_3$};
 \node[anchor=east] at (-1.6,0) {$B_{d-1}$};
 \node[anchor=west] at (9.6,0) {$B_0$};
\end{tikzpicture}
\caption{One recursive step, schematically. The left block represents the continuing branch. The lower arc closes the triangle on the three anchors. Upon contraction of the blocks the connections to $z$ may be parallel. A chosen connection is realized at a unit vertex.}
\label{fig:block}
\end{figure}

For a probability distribution on spanning trees of a block, compute deficits $2-\E\deg(v)$ within the block, without an additional vertex $*$. Their sum is two by the degree sum of a tree. The next lemma reserves a specified part of this total at the anchor.

\begin{lem}\label{block}
There is a distribution on maximum-weight spanning trees of $B_d(c)$ for which the anchor has deficit $r_d=2^{-d}$, all other nonunit vertices have deficit zero and every unit vertex has strictly positive deficit. In particular the sum available on the unit vertices is $2-r_d$.
\end{lem}

\begin{proof}
The single edge gives the result when $d=0$. For the next step take the three inner tree distributions independently. Contract each block, temporarily ignoring multiple edges. The resulting graph is the complete graph on $z,x_1,x_2,x_3$. With $r=r_{d-1}$ take the following mixture of spanning trees.
\begin{enumerate}
\item With probability $r$ take a uniform spanning tree of this complete graph.
\item With probability $1-r$ take $x_2x_3$ and $zx_1$, and one of $zx_2,zx_3$ chosen with equal probabilities.
\end{enumerate}
In the first distribution each edge has inclusion probability $1/2$. In the second distribution only the edge $x_2x_3$ of the anchor triangle occurs. Thus the expected numbers of new triangle edges incident to $x_1,x_2,x_3$ are $r,1,1$. They consume precisely the three inner anchor deficits. The expected degree of $z$ is
\[
 \frac32 r+2(1-r)=2-r/2.
\]
This leaves deficit $r/2=r_d$.

Each edge $zx_i$ in the contracted tree requires an actual endpoint which is a unit vertex in the $i$-th block. Choose that endpoint with probabilities proportional to the original deficits there, independently of the realized inner trees. There is at most one such edge in the chosen tree for a given block. Its probability of occurrence is strictly less than one, since $r>0$ and the uniform tree component omits that edge with probability $1/2$. The sum of unit deficits in the block is at least one. Consequently the probability of using each unit vertex is strictly below its original deficit. This proves the required strict positivity.

The union of these edges with the inner trees is a spanning tree. Every internal edge of the blocks has larger weight than the new connections. Thus one may first maximize inside the blocks and then choose any tree of the contracted graph using the equal-weight connections. By the threshold criterion, every tree just constructed is maximum-weight.
\end{proof}

\subsection{Attaching the final triangle}

Take the three blocks $B_d(1/2)$, $B_0(1/2)$, $B_0(1/2)$ with anchors $z,a,b$ and add the triangle on the anchors. Denote the resulting graph by $\G_d$ and the prescribed weights by $w$. There are $6+5d$ vertices. In $\G_d^*$ all block edges have weight greater than one, all three triangle edges and all edges from $*$ to unit vertices have weight one, and every other edge from $*$ has smaller weight.

Choose the three inner trees as in Lemma~\ref{block}. With $r=r_d$, take $za$ alone with probability $r/2$, $zb$ alone with probability $r/2$ and neither with probability $1-r$ among those two edges. Independently include $ab$ with probability $1-r/2$. The result between the three blocks is a forest. The expected increments at the anchors are
\[
 r,\quad r/2+1-r/2,\quad r/2+1-r/2.
\]
All three anchor deficits are exhausted exactly.

For each resulting component attach one edge from $*$ to a unit vertex chosen proportionally to the original unit deficits in that component. Conditional on the chosen triangle edges, the sum of those deficits is at least one, so each individual unit has additional expected degree at most its original deficit. The inequality is strict in the unconditional expectation, since each block has positive probability to be joined to another and the sum in such a component is at least two. All supported trees maximize weight at $w$ by the threshold criterion.

Equations \eqref{dualineq} and \eqref{stardeg} now yield
\begin{equation}\label{dyadvalue}
 L(\G_d)=f(w)=\E\deg_T(*)
       =3-(r+1-r/2)=2-\frac1{2^{d+1}}.
\end{equation}
Indeed the degree of $*$ counts the components remaining after the triangle choices. Set $D=2^{d+1}$. The weights start at $1/2$ and change along the recursion by $c\mapsto(1+c)/2$. Thus $Dw$ is integral. Every selected tree in $\G_d^*$ only uses edges of weight at least $1=2w_z$, as required by Lemma~\ref{joincopies}. This gives both the local and the global asserted values in Theorem~\ref{intro:denom} for this denominator.

\subsection{Rigidity of the maximizing vector}

For later reuse consider one recursive step of a block in a larger tree. Suppose all unit vertices are known to have weight one for another maximizing vector, and suppose the distribution allows all trees of the contracted complete graph at this step, independently of choices at other steps. More precisely, it suffices that any two choices here can be extended with identical other edges wherever possible, choosing one fixed representative for each possible contracted edge. In our construction this follows from independence of the inner trees, positive weight on the uniform tree distribution, and the use of expected rather than realized deficits when choosing endpoints.

Equality of all supported tree weights for the second maximizing vector implies equality of the six contracted edge weights by the triangle exchange used in Section~\ref{sec:eleven}. Each of the three edges through the new anchor has weight $1+c'$ if the weight there is $c'$. Therefore the other three edge weights give
\[
 x'_1+x'_2=x'_1+x'_3=x'_2+x'_3=1+c',
\]
where primes denote the unknown weights. Thus each $x'_i=(1+c')/2$. This implication propagates all the way down the continuing branch.

For $d\ge1$, every unit vertex of $\G_d$ has positive deficit and hence weight one at every optimum. The last triangle has positive probabilities for the empty selection and for each of the three single edges. Comparing the corresponding supported trees fixes all three sums at one, so $w_z=w_a=w_b=1/2$ is forced. The propagation argument fixes every remaining vertex. We conclude that $w$ is unique for $d\ge1$. The local leading pole for $\G_d$ is simple, as is the global leading pole for the connected doubled graph. At $d=0$ the value calculation still holds but the empty selection in the last triangle has probability zero, and we do not use the rigidity argument there.

\section{Odd denominators and simple leading poles}\label{sec:odd}

The dyadic construction alone leaves open whether only small primes can divide the denominators. A modification keeps a second nonzero deficit at a vertex deep inside the continuing branch. The outer edges then impose a closing equation on the repeated halving operation.

\subsection{Reserving a second deficit}

Fix $d\ge1$, put $D=2^d+1$, and let $c=1/D$. Start with $B_d(c)$ and denote its outer anchor by $z$. Follow the first child at each recursive step down to the innermost $B_0$ and denote that child's anchor by $x$. Its prescribed weight is
\[
 1-\frac{1-c}{2^d}=1-c.
\]
We modify the tree distribution inside this block, preserving the weights. At the first step up from the innermost $B_0$, choose the complete graph mixture of Lemma~\ref{block} with parameter $1-c$ in place of one. Since $x$ is the first child anchor, the number of new edges at $x$ has expectation $1-c$. This leaves deficit $c$ there. The new anchor has deficit $(1-c)/2$ and the other two child anchors have zero deficit.

At each subsequent step, use as mixture parameter the remaining deficit at the anchor of the continuing child. The deficit there goes to zero and the new anchor receives half its former value. The vertex $x$ is untouched, because the outer connections to a block other than its anchor are all at unit vertices. In particular $x$ is not a unit vertex. At any positive intermediate depth $j$ the two remaining nonunit deficits are
\[
 c,\qquad (1-c)/2^j.
\]
The sum of deficits at the unit vertices is therefore $2-c-(1-c)/2^j\ge1$. At each step the endpoint selections of Lemma~\ref{block} are valid and leave strict positivity at every unit vertex. No new edge weight is introduced by changing the mixing probabilities. The trees still maximize the prescribed weight, and all trees of the contracted complete graph are still available at every step. At the final step the deficit at $z$ equals $(1-c)/2^d=c$.

\subsection{Closing the chain}

Add two disjoint blocks $B_0(1-c)$ and $B_0(c)$ with anchors $a,b$ respectively. Use exactly the connections
\[
 za,\qquad xb,\qquad ab.
\]
All have weight one, while all internal block edges have weight strictly greater than one. The new graph $\G'_d$ has the same order $6+5d$ as $\G_d$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
 \draw[draw=sea,fill=sea!4,rounded corners](-.5,-.6) rectangle (7.7,.65);
 \node at (3.6,.3){$B_d(c)$};
 \node[dot,label=above right:$z$] (z) at (0,-.25){};
 \node[dot,label=above left:$x$] (x) at (7.2,-.25){};
 \draw[edge,dotted](z)--(x);
 \node[dot,label=left:$a$] (a) at (0,-2.1){};
 \node[dot,label=right:$b$] (b) at (7.2,-2.1){};
 \draw[aux](z)--node[left]{$c$}(a)--node[above]{$1-c$}(b)--node[right]{$c$}(x);
 \node[unit] (A) at (0,-3.1){};
 \node[unit] (B) at (7.2,-3.1){};
 \draw[edge] (a)--(A) (b)--(B);
\end{tikzpicture}
\caption{The odd-denominator construction. The dotted segment represents an internal connection through the recursive block, possibly a path. Dashed edges carry their inclusion probabilities. Every dashed edge has weight one.}
\end{figure}

Among the first two connections choose $za$ alone with probability $c$, $xb$ alone with probability $c$ and neither with probability $1-2c$. Independently include $ab$ with probability $1-c$. Upon contraction of the three blocks these edges form a forest. At $z,x$ they consume the deficits $c,c$, and at $a,b$ they consume $c+1-c=1$ each. Connect each remaining component to $*$ by a unit vertex chosen proportionally to the original unit deficits in that component. As before their sum is at least one in each component and strictly larger whenever it comprises two blocks. Each block has a positive chance to join another, leaving positive deficits on all the unit vertices.

The maximum-weight property follows from the successive thresholds, including the fact that no edge from $*$ has weight greater than one. As in \eqref{dyadvalue},
\[
 L(\G'_d)=3-(2c+1-c)=2-\frac1D .
\]
The weights are integral multiples of $1/D$, since $1-c=2^d/D$ and the successive complements to one are obtained by halving it. The edge between the outer anchors of two copies would have weight $2c<1$, and the connecting paths to $*$ use no lighter edge. Lemma~\ref{joincopies} supplies the claimed global abscissa.

For uniqueness let $w'$ be any maximizing vector. Its unit coordinates equal one. Since $1-2c>0$, the empty choice and the three single-edge choices at the last threshold have positive probability. By exchange with the unit attachments,
\[
 w'_z+w'_a=w'_x+w'_b=w'_a+w'_b=1.
\]
This gives $w'_z+w'_x=1$. As all complete graph choices remain available in the block, the propagation argument of Section~\ref{sec:dyad} yields
\[
 w'_x=1-(1-w'_z)/2^d .
\]
Combining the two forces $(2^d+1)w'_z=1$. Thus $w'=w$ on the entire graph. This also gives simple leading poles for the local graph and its global double.

\subsection{Consequences for possible denominators}

The local and global fractions for both families have denominator exactly $D$ in lowest terms, since each differs from an integer by $1/D$. In particular consider $d=2^j$ in the odd family. The integers $F_j=2^{2^j}+1$ are pairwise coprime, since
\[
 \prod_{i<j}F_i=F_j-2
\]
by successive differences of squares, and all $F_i$ are odd. Infinitely many prime divisors occur. This proves Theorem~\ref{intro:denom}.

The two examples for a given $D$ also quantify how far the critical Euler levels can lie from the first one. In the global double, the index set $J$ consists of the single level $D$. For the dyadic family this level equals $2^{d+1}$ on $12+10d$ vertices. Thus the least level attaining the maximum in the abscissa formula can grow exponentially with the order of a connected graph. The assertion concerns the optimization by integer levels. It does not give a lower bound for computing the abscissa by a different method.

\section{Comparison of the two distributions}\label{sec:comparison}

We conclude by putting the two enumerators side by side. For fixed $\G$ and fixed length $k$, define
\[
 C_{\G,R}(U)=\sum_{i\ge0}c_i(\G,R)U^i.
\]
The degree is bounded by $\floor{kn/2}$ by Proposition~\ref{prop:degree}. Equations \eqref{eq:balance}, \eqref{eq:squares} and \eqref{main:P} give
\[
 C_{\G,R}(1)=P_{\G,k}(q,1),\qquad
 C_{\G,R}(q^2)=P_{\G,k}(q,q).
\]
Both right sides are polynomial in $q$ with nonnegative coefficients in $q-1$.

There is also an exact divisibility statement. For any $i\ge1$ write $[i]_Z=1+Z+\cdots+Z^{i-1}$. Then
\[
 \sum_{i\ge1}[i]_{q^2}\,c_i(\G,R)
 =\frac{q^{k(n+m)}-K_k(q)}{q^2-1}.
\]
The right hand side is a polynomial in $q$ by Lemma~\ref{division}. Thus even this sum with positive weights can be polynomial while the individual terms fail to be PORC. Signed combinations in the universality result isolate what such a weighted sum suppresses.

A related statement records the freedom in any one degree against a fixed polynomial description of the class side. Use the quotient by $\mathcal R$ of Section~\ref{sec:arithmetic}, and regard the image of $C_{\G,R(p)}(U)$ as a polynomial with coefficients in that vector space. The two identities show it is divisible by
\[
 (U-1)(U-t^{2e})
\]
in the polynomial module over $\Q(t)$. Moreover its first $i_0$ coefficients vanish by Theorem~\ref{intro:characters}. Dividing successively by the two monic factors is legitimate in this module. The vanishing conditions remain independent since $t^{2e}-1$ is invertible in $\Q(t)$. Therefore the image is of the form
\[
 U^{i_0}(U-1)(U-t^{2e})\,B_\G(U).
\]
The constant coefficients of the polynomials $B_\G$ span an infinite-dimensional space as the graph varies, even with a fixed lower bound on connectivity, by Theorem~\ref{independence} at the threshold. This locates independent arithmetic variation within the two constraints.

The constructions leave several specific questions. Can a single graph, with a known polynomial correction, replace the signed family for a prescribed affine variety? Can one control the individual character corrections at later indices over all chain rings of a fixed length? On the class side, the examples produce two sequences of reduced denominators. Determining all possible reduced denominators, and the least number of vertices needed for a given one, would further relate the discrete geometry of spanning trees to the analytic invariants of graphical groups.

\clearpage
\phantomsection

\end{document}